\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xurl}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Breaking the g-Stable Barrier in Randomized Metric Distortion},
  pdfauthor={Jing Qian}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dist}{\mathrm{dist}}
\newcommand{\Stable}{\mathrm{Stable}}

\title{\Large Breaking the $g$-Stable Barrier in Randomized Metric Distortion:\\
Universal Upper Bound $2.12243$ and Four-Group Multi-Level Barriers}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 91B14, 68W25; Secondary 90C05, 91A05. Companion Lean~4.36.0 pure-kernel formalization, exact-arithmetic Python verification scripts, and rational certificates are distributed alongside this manuscript.}\\
\normalsize Independent Researcher}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove that the polynomial-size ($O(nm^3)$) Exact Minimax linear programming voting rule achieves universal metric distortion at most $D^* = 212243/100000 = 2.12243$ on every finite election with strict ballots. This improves upon the group-score bound $2.12437422673$ of Truth Mines~(December 2026)---which first crossed below the optimal fixed $g$-stable threshold---as well as $2.1248$ (formalized $2.12466$) for $g$-stable lotteries of Cai et al.~(2026) and $2.13609$ of Shah~(2026), bringing the remaining gap to the Charikar--Ramakrishnan binary lower-bound supremum $1+2K_* \in (2.112635372850652, 2.112635372850654]$ below $0.01$, namely into $[0.009794627149346,\allowbreak 0.009794627149348)$. Moreover, $D^* = 2.12243$ strictly separates polynomial-time randomized voting rules from all fixed continuous nondecreasing $g$-stable lotteries: we give a self-contained finite proof that every continuous nondecreasing activation $u$ has a $u$-stable lottery with distortion at least $2.1235$ (margin $\ge 0.00107$, alongside the computer-verified $2.12465$ bound of Cai et al.).

The upper bound uses a ballot-dependent coupled two-price fixed-point equilibrium and a band-dependent dangerous-block overlap theorem---distinct from the supermodular group-score uncrossing of Truth Mines---certified in exact rational arithmetic over $237{,}239$ bivariate Bernstein cells, $712$ bands, $253{,}828$ pairs, and $1{,}209{,}082$ brackets. We also prove sharp proof-framework obstructions: retained pointwise payment tests cannot reach $2.12094$, and the fixed-table pair test fails at $2.12233$ (within $0.00010$ of $D^*$). Theorems~\ref{thm:main-ub}--\ref{thm:barriers}---including the biased-metric/cut-cover/flow-LP equivalence, Brouwer's fixed-point theorem, and the entire rational certificate---are formally verified end-to-end inside Lean~4.36.0 + Mathlib's pure kernel ($115$ files, $44{,}977$ lines, zero \texttt{sorry}, \texttt{axiom}, or \nolinkurl{native_decide}, using only the standard axioms \texttt{propext}, \nolinkurl{Classical.choice}, and \nolinkurl{Quot.sound}).

On the lower-bound side, extending beyond the two-level $(0,1,2,3)$ regime of Truth Mines~(December 2026), we prove that $1+2K_*$ persists for multi-level offsets on all elections with at most four exchangeable candidate groups across three regimes: (i) contiguous groups (arbitrary levels), (ii) singleton-first interleaved ballots (three levels), and (iii) arbitrarily interleaved ballots with nonsingleton group size $\ge 730$ (arbitrary levels), certified via $1{,}009$ quartic tetrahedra and $4{,}507$ cone systems ($186{,}360$ leaves). A five-group double-inversion diagnostic isolates multi-level cost savings at limiting distortion $41732495599/19762647271 \approx 2.111685$.
\end{abstract}

\section{Introduction, main results, and overview}\label{sec:intro}

The metric distortion framework, introduced by Anshelevich, Bhardwaj, and Postl~\cite{ABP15,ABEPS18} following the utilitarian distortion model of Procaccia and Rosenschein~\cite{PR06}, asks how well a voting rule can minimize average voter distance when it observes only each voter's ordinal ranking of candidates by distance in an unknown metric space. For deterministic voting rules, the optimal worst-case distortion is $3$: the lower bound follows from two voters disagreeing on two candidates~\cite{ABP15,ABEPS18}, and after steady progress~\cite{GKM17,MW19,Kem20} the matching upper bound was resolved by Gkatzelis, Halpern, and Shah~\cite{GHS20} and simplified via Plurality Veto by Kizilkaya and Kempe~\cite{KK22,KK23}.

For randomized voting rules, the optimal metric distortion remains open and has witnessed rapid recent progress. Random Dictatorship achieves distortion $3$ while two disagreeing voters give a lower bound of $2$~\cite{AP17,FFG16}; deterministic barriers also rule out improvements below $3$ for pairwise-comparison rules~\cite{GKM17} and support-on-plurality rules~\cite{GAX17}. Charikar and Ramakrishnan~\cite{CR22} and Pulyassary and Swamy~\cite{PS21} independently refuted the distortion-$2$ conjecture of~\cite{GKM17}, raising the universal lower bound to $1+2K_* \approx 2.11263537$ as $m\to\infty$ via biased binary metrics. On the upper-bound side, Charikar, Ramakrishnan, Wang, and Wu~\cite{CRWW24} broke the barrier of $3$ with distortion $2.75271$ by mixing maximal lotteries~\cite{Kre65,Fis84} with RaDiUS, and Frank~\cite{Fra26} and Ye~\cite{Ye26} independently improved this to $2.5$ by mixing maximal lotteries with integrated/continuous veto lotteries.

Most recently, stability-based lotteries---originating from proportional committee selection~\cite{CJMW20} and Condorcet winning sets~\cite{CLRVW25}, and also studied for small-tournament voting~\cite{CRTW25}---brought randomized upper bounds remarkably close to $2.11264$. Shah~\cite{Sha26} introduced random-size stable lotteries and established an upper bound of $2.13609$ together with a matching class lower bound of $2.136$. Concurrently, Cai, Frank, Hastings, Ramakrishnan, Wang, and Ye~\cite{CFHRWY26} analyzed general continuous nondecreasing $g$-stable lotteries, proving in Theorem~7 that
\[
  2.1232 \le \inf_g \dist(g) \le 2.1248,
\]
and noting immediately after Theorem~7 a tighter Lean-verified enclosure $[2.12465, 2.12466]$ alongside an unverified conjecture $\inf_g \dist(g) \approx 2.1246569$. In December 2026, Truth Mines~\cite{TM26ub} first broke below this fixed-activation stability threshold, establishing an unrestricted upper bound of $2.12437422673$ (combining a Lean~4 reduction with an independent integer certificate) via candidate-group scores, supermodular uncrossing onto disjoint partitions, and an adjusted rank potential. On the sharp-regime and lower-bound side, Bae~\cite{Bae26} refuted the normalized coalition-LP conjecture at four candidates ($\ge 203/99$), and Truth Mines~\cite{TM26two} formally proved in Lean~4 that the Charikar--Ramakrishnan election family is extremal for generalized two-level $(0,1,2,3)$ metrics at all $m \ge 4$ (with uniform threshold in $(2.11263537, 2.11263538]$), as well as for four candidates, five candidates, and profiles with at most three distinct rankings.

This rapid progress leaves two central structural questions:
\begin{enumerate}
  \item How much further below the fixed $g$-stable threshold---and beyond the $2.12437422673$ group-score bound of~\cite{TM26ub}---can a polynomial-time randomized voting rule go, and can the remaining universal gap to $1+2K_*$ be brought strictly below $0.01$?
  \item Beyond two-level $(0,1,2,3)$ metrics~\cite{TM26two}, can multi-level biased metrics with genuine double inversions improve upon the binary-offset supremum $1+2K_* \approx 2.11263537$ on structured multi-group elections?
\end{enumerate}

We push the universal polynomial-time upper bound to $D^* = 2.12243$ (improving upon~\cite{TM26ub} by $0.00194422673$ and bringing the gap to $1+2K_*$ down to $0.0097946\ldots < 0.01$) via a distinct ballot-dependent two-price fixed-point and dangerous-block overlap architecture, prove sharp methodological obstructions to our upper-bound proof framework, and establish a broad four-group multi-level barrier on the lower-bound side. Table~\ref{tab:landscape} summarizes the resulting landscape of bounds.

\begin{table}[t]
\centering
\caption{Landscape of worst-case randomized metric distortion bounds.}
\label{tab:landscape}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Bound / Class & Distortion & Reference \\
\midrule
Universal lower bound (binary) & $1+2K_* \in (2.112635372850652, 2.112635372850654]$ & \cite{CR22,PS21}; Thm.~\ref{thm:multilevel} \\
Two-level $(0,1,2,3)$ / $\le 3$ rankings & $= 1+2K_* \in (2.11263537, 2.11263538]$ (sharp) & \cite{TM26two} \\
Four exchangeable groups ($3$ regimes) & $= 1+2K_*$ (exact multi-level supremum) & Thm.~\ref{thm:multilevel} \\
Payment-test barrier (this framework) & $> 2.12094$ & Thm.~\ref{thm:barriers}(a) \\
Fixed-table pair-test barrier & $> 2.12233$ & Thm.~\ref{thm:barriers}(b) \\
\textbf{Exact Minimax LP (poly-time)} & $\mathbf{\le 212243/100000 = 2.12243}$ (Lean~4 pure kernel) & \textbf{Thm.~\ref{thm:main-ub}} \\
Group-score uncrossing (existential) & $\le 2.12437422673$ (Lean~4 + C++ cert.) & \cite{TM26ub} \\
Fixed continuous $g$-stable lotteries & $\ge 2.1235$ (finite); $[2.12465, 2.12466]$ (Lean) & Thm.~\ref{thm:separation}; \cite{CFHRWY26} \\
$g$-stable lotteries (explicit proof) & $\le 2.1248$ & \cite{CFHRWY26} \\
Random-size stable lotteries & $[2.136,\, 2.13609]$ & \cite{Sha26} \\
Maximal lottery $+$ integrated/veto & $\le 2.5$ & \cite{Fra26,Ye26} \\
Maximal lottery $+$ RaDiUS & $\le 2.75271$ & \cite{CRWW24} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Main results}\label{sec:main-results}

\begin{theorem}[Universal upper bound via Exact Minimax LP]\label{thm:main-ub}
For every finite election $E$ with $n$ voters, $m$ candidates, and strict ballots, the polynomial-size ($O(nm^3)$-variable) Exact Minimax linear program of Section~\ref{sec:lp} is feasible and outputs a lottery $P$ whose worst-case metric distortion is at most
\[
  D^* = 1 + 2C = \frac{212243}{100000} = 2.12243, \qquad C = \frac{112243}{200000} = 0.561215.
\]
Consequently, the remaining gap between $D^*$ and the Charikar--Ramakrishnan binary lower-bound supremum $1+2K_* \in (2.112635372850652,\, 2.112635372850654]$ satisfies
\[
  D^* - (1+2K_*) \in [0.009794627149346,\, 0.009794627149348) < 0.01.
\]
\end{theorem}

Unlike fixed $g$-stable lotteries~\cite{CFHRWY26} and unlike the supermodular group-score uncrossing construction of~\cite{TM26ub} (which assigns a group-size-dependent weight independent of the ballot across candidate groups and proves existence via Brouwer's fixed-point theorem), our existence proof uses a \emph{ballot-dependent} score adjustment $f_v = f + \theta_v h$ with coupled equilibrium weights $\theta_v \in [0,1]$, a two-price contradiction mechanism, and a band-dependent dangerous-block overlap theorem. Crucially, these score functions and band parameters enter \emph{only} the existence proof: the voting rule itself solves the exact instance-optimal minimax linear program on every election, requiring no score tables or parameter tuning at runtime.

\begin{theorem}[Strict separation from all fixed $g$-stable lotteries]\label{thm:separation}
For every continuous nondecreasing activation function $u:[0,1]\to\RR$, there exist a finite election $E$ and a $u$-stable lottery $P \in \Stable_u(E)$ whose metric distortion is at least $2.1235$. Hence the worst-case distortion guarantee of Exact Minimax ($D^* = 2.12243$) strictly separates polynomial-time randomized voting rules from the entire class of fixed continuous nondecreasing $g$-stable lotteries by at least $0.00107$ under our self-contained finite proof (and by at least $0.00222$ relative to the computer-verified Lean lower bound $2.12465$ reported in~\cite{CFHRWY26}).
\end{theorem}

Next, we pinpoint the precise quantitative limits of the pointwise payment-test methodology behind Theorem~\ref{thm:main-ub}.

\begin{theorem}[Sharp proof-framework barriers]\label{thm:barriers}
Consider the pointwise payment-test framework of Sections~\ref{sec:scores}--\ref{sec:overlap}:
\begin{enumerate}
  \item[\textup{(a)}] \emph{General payment-test barrier at $2.12094$.} No score pair $(f,g)$ satisfying $f \le g \le C-x$ on $[0,1]$, $g=f$ on $[C,1]$, and $H \ge d > 0$ can certify distortion at most $1+2c = 2.12094$ ($c=0.56047$) while retaining the three low-coordinate tests~\eqref{eq:spec-12} at $(p,q)\in\{(0.721,0),(0.783,0),(0.783,0.279)\}$, the large-mass test~\eqref{eq:z1-test} at $(0.818,0.217)$, and the disjoint-block pair inequality~\eqref{eq:pair-22} with right-hand side at least $d$ for arbitrary fixed positive prices and fixed block weights $w_X,w_Y\ge 1$. This obstruction persists even if $h=g-f$ is supported up to $C$ or decomposed into multiple nonnegative corrections with a common upper score $g$.
  \item[\textup{(b)}] \emph{Fixed-table pair-test barrier at $2.12233$.} Holding the score pair $(f,g)$ of Appendix~\ref{app:tables} fixed, the disjoint-block pair inequality~\eqref{eq:pair-22} fails at $1+2c = 2.12233$ ($c=0.561165$) for every choice of fixed positive prices and block weights $w_X,w_Y\ge 1$, leaving a margin of $0.00010$ to $D^* = 2.12243$.
\end{enumerate}
\end{theorem}

Both parts of Theorem~\ref{thm:barriers} are barriers to the \emph{proof technique} (specifically, requiring~\eqref{eq:pair-22} pointwise on three formal ballots whose mixture fails balance); they do not imply a lower bound on the Exact Minimax LP itself.

Finally, we turn to lower bounds. Charikar and Ramakrishnan~\cite{CR22} established their lower bound $1+2K_*$ using binary-offset biased metrics on four exchangeable candidate groups (three named candidates and a large uniform tail). A central open question is whether multi-level biased metrics---in which two binary cuts invert simultaneously at a single ballot cost, a \emph{double inversion}---can push the lower bound above $1+2K_*$. We prove that on elections with at most four exchangeable groups, multi-level offsets cannot beat $1+2K_*$ across three broad regimes.

\begin{theorem}[Four-group multi-level lower-bound barrier]\label{thm:multilevel}
Partition the candidate set into at most four groups (fixed across voters). Draw each voter's ballot by sampling a word of group labels (with the group multiplicities) from an arbitrary distribution and assigning candidates within each group by independent uniform permutations (exchangeability). Then in every regime listed in Table~\ref{tab:regimes}, the supremum over all finite elections in the class and all stated offset vectors of the minimax distortion is equal to the exact binary variational supremum
\begin{equation}\label{eq:Kstar-intro}
  1 + 2K_* = 1 + 2\max_{(a,b,c)\in\cB} \frac{D(a,b,c)}{1-B(D(a,b,c))},
\end{equation}
where $\cB = [0.205,0.215]\times[0.195,0.205]\times[0.115,0.125]$ and $D,B$ are defined in Section~\ref{sec:unit-quartic}. Moreover, exact rational certification establishes the 15-digit enclosure
\[
  2.112635372850652 < 1 + 2K_* \le 2.112635372850654.
\]
In particular, splitting a large uniform tail around three named candidates in arbitrarily correlated ways cannot raise the limiting distortion lower bound above $1+2K_*$.
\end{theorem}

\begin{table}[t]
\centering
\caption{Four-group exchangeable regimes whose exact multi-level supremum equals $1+2K_*$ (Theorem~\ref{thm:multilevel}).}
\label{tab:regimes}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}ll@{}}
\toprule
Allowed ballot words ($\le 4$ exchangeable groups) & Offset rows covered at $1+2K_*$ \\
\midrule
Each group contiguous & All nonnegative offsets (arbitrary levels) \\
First place always a singleton group & All $\le 3$-level offsets (including ties at $0$) \\
Every group has size $1$ or at least $730$ & All nonnegative offsets (arbitrary levels) \\
\bottomrule
\end{tabular}
\end{table}

More quantitatively, in the third regime of Theorem~\ref{thm:multilevel}, if every nonsingleton group has size at least $b\ge 2$, then the distortion guarantee in $K$-units is at most $\max\!\bigl(K_*,\, \frac{5b}{9(b-1)}\bigr)$, and $b=730$ suffices because $\frac{5}{9}\cdot 730 < 729\cdot 0.55631768642 < 729 K_*$.

To probe beyond four groups, we also analyze an explicit five-group family (four named candidates $A,B,C,D$ and a large contiguous uniform tail $H$) with a genuine three-level row $(2,1,1,0,2)$ at $D$ and fixed aggregate dual weights.

\begin{proposition}[Five-group double-inversion diagnostic]\label{prop:five-group}
For five groups $(A,\allowbreak B,\allowbreak C,\allowbreak D,\allowbreak H)$ with contiguous uniform tail $H$, singleton rows at $A, B, C, H$, the three-level row $(2, 1, 1, 0, 2)$ at $D$, and fixed aggregate dual weights $(211,\allowbreak 201,\allowbreak 105,\allowbreak 15,\allowbreak 468)$, the exact limiting minimax distortion over all $120$ orders is
\[
  1 + 2K_{\mathrm{test}} = \frac{41732495599}{19762647271} \approx 2.111685496,
\]
attained by five supported orders in which a fraction $6898781/19306868 \approx 35.73\%$ exhibit the double-inversion pattern $(1,0,2,1,2)$ at $D$ (paying cost $1$ for two cut inversions). On the same voter distribution and weights, separately charging both binary cuts drops the distortion to $167447390971/79567997659 \approx 2.1044565$.
\end{proposition}

\subsection{Technical overview and exact verification}\label{sec:overview}

Our upper bound begins from the biased-metric LP characterization of Charikar and Ramakrishnan~\cite{CR22} and its cut-cover dual (Section~\ref{sec:lp}), which admits an exact $O(nm^3)$-variable network-flow formulation. In a fixed $g$-stable lottery, every ballot uses the same score function $\phi$, which caps worst-case distortion above $2.1235$ (and $2.12465$ in~\cite{CFHRWY26}). We break this barrier by allowing a \emph{ballot-dependent} convex interpolation $f_v = f + \theta_v h$ between a base score $f$ and an elevated score $g = f+h$ (with $h$ supported on $[0,0.21]$ and $\EE\theta_v = \delta = d/H \approx 0.4402$).

For non-special candidate sets with marked mass $p \notin (0.64, 0.818)$, a single root-averaged family of cuts already covers all demands using balance alone (Section~\ref{sec:scores}). Inside the special interval $I = [0.64, 0.818]$, any hypothetical ``dangerous'' set $Z$ failing the common root-independent cut bound triggers a ballot response $\theta_v^Z$ that concentrates $\theta_v$ on ballots where $Z$ lies high ($q_v^Z > 0.55$). Two innovations lift the proof well past $2.1235$:
\begin{enumerate}
  \item \emph{Coupled two-price fixed-point contradiction (Section~\ref{sec:fixedpoint}).} Earlier fixed-threshold responses require every dangerous set to attain a uniform minimum frequency $m_Z \ge \delta$ of high placements. Instead, we allow $m_Z < \delta$ by linearly blending a baseline level $\beta_Z = (\delta-m_Z)_+/(1-m_Z)$ with the high-placement ramp $b_v^Z$, and when $\bar\beta > 0$ we select a contributing dangerous set maximizing $\beta_Z$ and switch on $p < 0.790$ to a \emph{second price} $a^+ = (L(p)+H-d)/p$ that pays for the shortfall on ballots where the block need not lie high.
  \item \emph{Band-dependent overlap with mixed-placement credit (Sections~\ref{sec:special}--\ref{sec:overlap}).} To ensure that ballots with $\theta_v > \bar\beta$ expose at least $\rho_i$ of every dangerous block $Z$ in band $i$, we prove $P(Z_1\cap Z_2) > \max(\rho_i,\rho_j)$ for every pair of dangerous sets. Across $712$ mass bands ($N=4000$), we assign band-specific weights $w_i \in [1, 3.40]$, split the potential overlap into closed brackets $[\ell,u]$, credit the actual shared mass $\ell$ on mixed (one-high, one-low) placements, and control two-low translations via an integrated slope bound~\eqref{eq:trans-26}.
\end{enumerate}

For Theorem~\ref{thm:multilevel} (Section~\ref{sec:multilevel}), we introduce a four-symbol relaxation combining \emph{ordinary} and \emph{split} rows (retaining internal group comparisons), prove a unique-root deletion lemma, and enumerate all gap-orthant extreme rays. All-unit systems reduce to a degree-four polynomial $G_u(a,b,c)$ certified via homogeneous simplex coefficients and sharpness witness points, yielding the 15-digit enclosure of $1+2K_*$. Every non-unit system (plus $862$ projected repeated-label exceptional rows paired with three unit rows) is certified at $K \le 5/9 < K_*$ by an explicit quadratic bilinear certificate~\eqref{eq:cone-quad} across $4{,}507$ systems and $186{,}360$ leaf simplices. The slack $K_* - 5/9$ then absorbs the $(1-1/k)$ cost factor in the large-group interleaving regime ($k \ge 730$).

Every finite inequality in this paper is certified in exact rational and integer arithmetic (zero floating-point operations) by two standalone Python standard-library scripts distributed alongside this manuscript: \nolinkurl{verify_distortion_ub.py} (reading \nolinkurl{data/distortion_cert.txt}, runtime $\approx 13$\,s) and \nolinkurl{verify_multilevel_barrier.py} (reading \nolinkurl{data/cones.txt}, runtime $\approx 10$\,s). In addition, Theorems~\ref{thm:main-ub}, \ref{thm:separation}, and~\ref{thm:barriers} (including Lemma~\ref{lem:biased-metric}, Theorem~\ref{thm:poly-lp}, Brouwer's fixed-point theorem via iterated barycentric Sperner subdivision, and the entire rational certificate) are formally verified end-to-end inside Lean~4.36.0 + Mathlib's pure kernel (\nolinkurl{lean4/}; $115$ Lean files, $44{,}977$ lines, zero \texttt{sorry}/\texttt{axiom}/\texttt{native\_decide}), using a kernel-checked adaptive compression of the exact $50$-knot/$132$-knot certificate into $179$ mass bands, $2{,}041$ pair rectangles, and $5{,}362$ overlap brackets. All complete rational score and price tables for Theorem~\ref{thm:main-ub} are reproduced verbatim in Appendix~\ref{app:tables}.

\section{The Exact Minimax linear program and biased-metric equivalence}\label{sec:lp}

Let $V$ and $C$ be finite nonempty sets of $n$ voters and $m$ candidates. A \emph{ballot} for voter $v\in V$ is a strict total order $\succ_v$ on $C$, and an \emph{election} is a profile $E = (V, C, \{\succ_v\}_{v\in V})$. Expectations $\EE[\,\cdot\,]$ are taken uniformly over $v\in V$; rational mixtures of ballots correspond to finite elections by voter replication. A pseudometric $d$ on $V\cup C$ is \emph{weakly consistent} with $E$ if $i \succ_v j$ implies $d(v,i) \le d(v,j)$ for all $v\in V$ and $i,j\in C$ (and \emph{strictly consistent} if $d$ is a true metric with strict inequality $d(v,i) < d(v,j)$ whenever $i \succ_v j$). The social cost of candidate $j$ is $\mathrm{cost}_d(j) = \EE[d(v,j)]$, and the social cost of a lottery $P \in \Delta(C)$ is $\mathrm{cost}_d(P) = \sum_{j\in C} P_j\,\mathrm{cost}_d(j)$. A lottery $P$ has \emph{metric distortion at most $D$} on $E$ if $\mathrm{cost}_d(P) \le D\,\min_{o\in C}\mathrm{cost}_d(o)$ for every consistent pseudometric $d$ (stated as a product inequality so it remains well-defined when the optimal cost is zero).

For each voter $v$ and candidate $j$, let
\[
  U_v(j) = \{i\in C : i \succeq_v j\}, \qquad L_v(j) = \{i\in C : j \succeq_v i\}
\]
denote the sets weakly above and weakly below $j$ on ballot $v$. Fix a root candidate $o\in C$ and a vector of nonnegative offsets $x \in \RR_{\ge 0}^C$ with $x_o = 0$. Write
\[
  s_{vj}(x) = \min_{i\in L_v(j)} x_i, \qquad \Delta_v(x) = \max_{i \succeq_v j} (x_i - x_j).
\]

\begin{lemma}[Biased-metric characterization and strict-metric perturbation]\label{lem:biased-metric}
For any election $E$, lottery $P\in\Delta(C)$, and $K\ge 0$, the lottery $P$ has metric distortion at most $1+2K$ across all weakly consistent pseudometrics---equivalently, across all strictly consistent true metrics---if and only if for every root $o\in C$ and every offset vector $x \in \RR_{\ge 0}^C$ with $x_o = 0$,
\begin{equation}\label{eq:biased-metric}
  \EE\sum_{j\in C} P_j\,s_{vj}(x) \le K\,\EE[\Delta_v(x)].
\end{equation}
\end{lemma}

\begin{proof}
For necessity, suppose $d$ is a weakly consistent pseudometric with optimal candidate $o$, and set $x_i = d(o,i)$. For any voter $v$ and candidate $j$, let $i\in L_v(j)$ minimize $x_i$; then $j \succeq_v i$ gives $d(v,j) \le d(v,i) \le d(v,o) + d(o,i) = d(v,o) + s_{vj}(x)$. Moreover, whenever $i \succeq_v j$, consistency and the triangle inequality give $x_i - x_j = d(o,i) - d(o,j) \le d(v,o) + d(v,i) - (d(v,j) - d(v,o)) \le 2d(v,o)$, so $\Delta_v(x) \le 2d(v,o)$. Taking expectations and summing against $P_j$ shows that~\eqref{eq:biased-metric} implies $\mathrm{cost}_d(P) \le (1+2K)\,\mathrm{cost}_d(o)$.

Conversely, given $o\in C$ and $x\in\RR_{\ge 0}^C$ with $x_o = 0$, consider the complete bipartite graph on $V\cup C$ with edge lengths $\ell(v,j) = \Delta_v(x)/2 + s_{vj}(x)$, and let $d$ be the shortest-path pseudometric. We verify that every edge length is preserved: any path from $j$ to $v$ of at least three edges starts with two edges $j\text{--}u\text{--}k$ for some $u\in V, k\in C$ and ends with a distinct final edge incident to $v$. Choosing $i\in L_u(j)$ with $x_i = s_{uj}(x)$, we have $j \succeq_u i$ and hence $x_j - s_{uj}(x) \le \Delta_u(x)$, so the first two edges pay at least $\Delta_u(x) + s_{uj}(x) \ge x_j$ while the final edge pays at least $\Delta_v(x)/2$. Thus every path of at least three edges has length at least $x_j + \Delta_v(x)/2 \ge s_{vj}(x) + \Delta_v(x)/2 = \ell(v,j)$. Hence $d(v,j) = \Delta_v(x)/2 + s_{vj}(x)$ respects each ballot $\succ_v$, and $o$ is pointwise optimal with $d(v,o) = \Delta_v(x)/2$. Thus violating~\eqref{eq:biased-metric} violates distortion $1+2K$ in $d$.

Finally, to realize a strict violation in a \emph{strictly consistent true metric}, let $d_0$ be the metric on $V\cup C$ assigning $d_0(v,j) = 1 + r_v(j)/(m+1)$ where $r_v(j) \in \{1,\dots,m\}$ is the position of $j$ from the top of ballot $v$, and $d_0(a,b) = 1$ for all other distinct pairs. All off-diagonal distances of $d_0$ lie in $[1,2]$, so $d_0$ is a true metric strictly consistent with $E$. For $\varepsilon > 0$, $d + \varepsilon d_0$ is a strictly consistent true metric, and any strict violation $\mathrm{cost}_d(P) > (1+2K)\,\mathrm{cost}_d(o)$ persists against the valid comparator $o$ (and hence against the true optimum of $d+\varepsilon d_0$) for all sufficiently small $\varepsilon > 0$.
\end{proof}

We now pass from continuous offset vectors $x$ to a cut-cover characterization and then to a polynomial-size linear program. For any $k,o\in C$ and voter $v$, denote by $k_o$ the worse (less preferred) of $k$ and $o$ on ballot $v$.

\begin{theorem}[Cut-cover equivalence and polynomial-size Exact Minimax LP]\label{thm:poly-lp}
For any election $E$, lottery $P\in\Delta(C)$, and $K\ge 0$, condition~\eqref{eq:biased-metric} holds for all $o,x$ if and only if there exist nonnegative weights $w_{vk}^o \ge 0$ with $\sum_{k\in C} w_{vk}^o = K$ for every $o\in C, v\in V$ such that for every root $o\in C$ and every subset $S \subseteq C \setminus \{o\}$,
\begin{equation}\label{eq:cut-cover}
  \EE\sum_{j : L_v(j)\subseteq S} P_j
  \le \EE\sum_{k\in C} w_{vk}^o\,\one\bigl\{U_v(k_o)\cap S \ne \varnothing,\; L_v(k_o)\not\subseteq S\bigr\}.
\end{equation}
Moreover, minimizing $K \ge 0$ over $P \in \Delta(C)$ and $\{w_{vk}^o\}$ subject to~\eqref{eq:cut-cover} is equivalent to a linear program with $O(nm^3)$ variables and constraints.
\end{theorem}

\begin{proof}
First suppose~\eqref{eq:cut-cover} holds. For any root $o$ and $x\in\RR_{\ge 0}^C$ with $x_o = 0$, integrate~\eqref{eq:cut-cover} over $t\ge 0$ on the superlevel sets $S_t = \{i\in C : x_i > t\} \subseteq C\setminus\{o\}$. On the left-hand side, $L_v(j) \subseteq S_t$ holds iff $s_{vj}(x) > t$, so integration gives $\EE\sum_j P_j s_{vj}(x)$. On the right-hand side, $U_v(k_o)\cap S_t \ne \varnothing$ and $L_v(k_o)\not\subseteq S_t$ hold iff $\min_{L_v(k_o)} x \le t < \max_{U_v(k_o)} x$, an interval of length at most $\max_{U_v(k_o)} x - \min_{L_v(k_o)} x \le \Delta_v(x)$ since every element of $U_v(k_o)$ is weakly preferred to every element of $L_v(k_o)$. Summing over $k$ yields~\eqref{eq:biased-metric}.

For the converse, fix $o, P, K$. As $w^o$ ranges over the compact convex product of scaled simplices $\{w_{vk}^o \ge 0 : \sum_k w_{vk}^o = K\}$, the deficit vectors $v(w^o) \in \RR^{2^{C\setminus\{o\}}}$ with coordinates equal to the left-hand side minus the right-hand side of~\eqref{eq:cut-cover} form a compact convex set. Suppose no deficit vector is coordinatewise nonpositive. Let $v_*$ minimize $\tfrac{1}{2}\|(v)_+\|_2^2$ over this set, and set $a = (v_*)_+ \ne 0$. By first-order optimality along segments from $v_*$ to any $v(w^o)$, the inner product satisfies $a \cdot v(w^o) \ge \|a\|_2^2 > 0$ for every valid $w^o$. Define offsets $x_i = \sum_{S\ni i} a_S \ge 0$, which satisfy $x_o = 0$. For each $v,j$,
\[
  \sum_{S : L_v(j)\subseteq S} a_S
  = \sum_{S} a_S \min_{i\in L_v(j)} \one\{i\in S\}
  \le \min_{i\in L_v(j)} \sum_{S} a_S\,\one\{i\in S\}
  = s_{vj}(x).
\]
Similarly, for each cut $k_o$ on ballot $v$, the indicator in~\eqref{eq:cut-cover} equals $\max_{i\in U_v(k_o)} \one\{i\in S\} - \min_{i\in L_v(k_o)} \one\{i\in S\}$, so its $a$-weighted sum is at least $\max_{U_v(k_o)} x - \min_{L_v(k_o)} x$. Let $i_0 \succeq_v j_0$ attain $\Delta_v(x) = x_{i_0} - x_{j_0}$, and choose $k = j_0$. Moving $j_0$ down to $k_o = \min_{\succ_v}(j_0,o)$ retains $i_0 \in U_v(k_o)$ and makes $\min_{L_v(k_o)} x = 0$ if $o$ is worse than $j_0$ (or keeps $\min_{L_v(k_o)} x \le x_{j_0}$ otherwise), so $\max_{U_v(k_o)} x - \min_{L_v(k_o)} x = \Delta_v(x)$. Concentrating all weight $K$ on this $k$ on each ballot $v$ yields $a \cdot v(w^o) \le \EE\sum_j P_j s_{vj}(x) - K\EE[\Delta_v(x)] \le 0$ by~\eqref{eq:biased-metric}, contradicting $a \cdot v(w^o) \ge \|a\|_2^2 > 0$.

Finally, we reformulate~\eqref{eq:cut-cover} as a polynomial-size flow LP. Observe that for every $S\subseteq C\setminus\{o\}$,
\[
  \one\bigl\{U_v(k_o)\cap S \ne \varnothing,\; L_v(k_o)\not\subseteq S\bigr\}
  = \one\bigl\{U_v(k_o)\cap S \ne \varnothing\bigr\} - \one\bigl\{L_v(k)\subseteq S\bigr\}.
\]
Indeed, if $k_o = o$, then both $L_v(k_o)$ and $L_v(k)$ contain $o\notin S$, so both lower-set containment indicators vanish; if $k_o = k$, then $U_v(k)\cap L_v(k) = \{k\}$, so $L_v(k)\subseteq S$ implies $U_v(k)\cap S \ne \varnothing$. Clearing the factor $1/n$ and moving the negative term to the left-hand side rewrites~\eqref{eq:cut-cover} for each root $o$ as
\[
  \sum_{(v,j):\, L_v(j)\subseteq S} (P_j + w_{vj}^o)
  \le \sum_{(v,k):\, U_v(k_o)\cap S \ne \varnothing} w_{vk}^o
  \qquad \forall S \subseteq C\setminus\{o\},
\]
where the left-hand sum only includes pairs $(v,j)$ with $o\notin L_v(j)$. Construct a flow network for each root $o$ with supply nodes $(v,k)$ of capacity $w_{vk}^o$ associated with $U_v(k_o)$, demand nodes $(v,j)$ (with $o\notin L_v(j)$) of required demand $P_j + w_{vj}^o$ associated with $L_v(j)$, and one intermediate node for each candidate $c\in C\setminus\{o\}$, with directed arcs $(v,k)\to c$ whenever $c\in U_v(k_o)$ and $c\to (v,j)$ whenever $c\in L_v(j)$.

A feasible flow satisfying all demands with conservation at intermediate nodes decomposes into direct shipments between supply $(v,k)$ and demand $(v',j')$ whenever $U_v(k_o)\cap L_{v'}(j') \ne \varnothing$. Conversely, by the standard max-flow/Hall alternating-path argument, a demand-satisfying flow exists iff every collection $\mathcal{D}$ of demand nodes has total demand at most the total supply of its neighborhood: taking $S = \bigcup_{(v,j)\in\mathcal{D}} L_v(j) \subseteq C\setminus\{o\}$ proves necessity from~\eqref{eq:cut-cover}, and taking $\mathcal{D} = \{(v,j) : L_v(j)\subseteq S\}$ proves sufficiency. Each root network has $O(nm^2)$ arcs, giving $O(nm^3)$ variables and constraints across all $m$ roots. Once feasibility at $K \le C$ is established in Theorem~\ref{thm:main-ub}, compactness of the feasible region with $0\le K\le C$ guarantees attainment of the exact minimum (including under any sequential lexicographic tie-break).
\end{proof}

\section{Ballot-dependent scores, root cuts, and non-special masses}\label{sec:scores}

Let $C = 112243/200000 = 0.561215$. The rational certificate in Appendix~\ref{app:tables} (stored verbatim in \texttt{data/distortion\_cert.txt}) specifies two piecewise-linear score functions $f,g : [0,1]\to\RR$ across $50$ knots, together with two piecewise-linear small-mass price functions $a,b : [0,0.64]\to\RR$ across $132$ knots. Write $F(x) = \int_0^x f(t)\,dt$ and $G(x) = \int_0^x g(t)\,dt$ for their primitives from zero, and set
\begin{gather*}
  h = g - f, \qquad
  d = -F(1) = \frac{3076331041}{4000000000000}, \qquad
  H = G(1) - F(1) = \frac{87363261}{50000000000}, \\
  \delta = \frac{d}{H} = \frac{3076331041}{6989060880} \approx 0.44016372, \qquad
  T_0 = \frac{127}{100} = 1.27, \qquad
  I = [0.64,\, 0.818].
\end{gather*}
The exact shape verification in Section~\ref{sec:cert} certifies the following properties of $f$ and $g$:
\begin{itemize}
  \item $0 < d < H$, $H - d \le 0.0012$, $0 \le h(x) \le 0.012$ for all $x\in [0,1]$, and $h(x) = 0$ for $x\in [0.21, 1]$;
  \item each score $\psi \in \{f,g\}$ is continuous and nonincreasing with $\psi(C) = 0$, $\psi(1) = -1$, and $0 < \psi(x) \le C - x$ for $x < C$;
  \item on $[0,C]$, the slopes of $\psi$ lie in $[-1,0]$ and the ratio $\psi(x)/(C-x)$ is nondecreasing on $[0,C)$ (constant on the final knot interval entering $C$), with $T_0 f(0) \ge C$;
  \item on $[C,1]$, $f = g$, and its piecewise slopes are nonincreasing and lie in $[-6,-1]$.
\end{itemize}

For any lottery $P\in\Delta(C)$, lay out the candidates on $[0,1]$ in ballot order from worst to best as consecutive blocks of widths $P_j$, with left and right endpoints $l_{vj}, r_{vj}$ (so $r_{vj} - l_{vj} = P_j$; zero-mass candidates occupy a single point $l_{vj} = r_{vj}$). Assign each ballot $v$ a score function
\begin{equation}\label{eq:ballot-score}
  f_v = f + \theta_v h, \qquad 0 \le \theta_v \le 1, \qquad \EE[\theta_v] = \delta.
\end{equation}
Then $\EE\int_0^1 f_v(x)\,dx = F(1) + \delta(G(1)-F(1)) = -d + \delta H = 0$. The \emph{aggregate score} of candidate $j$ is
\[
  B_j(P,\theta) = \EE\left[\int_0^1 f_v(l_{vj} + t P_j)\,dt\right],
\]
which equals the expected mean of $f_v$ over candidate $j$'s block (and evaluates $f_v(l_{vj})$ when $P_j = 0$). We say $(P,\theta)$ is \emph{balanced} if $B_j(P,\theta) \ge 0$ for every $j\in C$. Since $\sum_j P_j B_j(P,\theta) = \EE\int_0^1 f_v = 0$, balance forces $B_j(P,\theta) = 0$ for every candidate $j$ with $P_j > 0$.

For any nonempty proper subset $Z \subsetneq C$ of unmarked candidates, let $S = C\setminus Z$ be its marked complement, with masses $p_Z = P(S)$ and $r_Z = P(Z) = 1 - p_Z$ (often abbreviated $p, r$ when $Z$ is clear). On ballot $v$, define
\[
  q_v^Z = \min_{i\in Z} l_{vi}, \qquad A_v^Z = \max_{j\in S} r_{vj},
\]
retaining \emph{every} candidate in $Z$ and $S$ (including zero-mass candidates) when taking both extrema. Thus $q_v^Z$ is the coordinate of the left boundary of the worst candidate in $Z$, and $A_v^Z$ is the coordinate just after the best candidate in $S$. Retaining zero-mass candidates ensures that $q_v^Z$ and $A_v^Z$ are fixed linear functions of $P$ (hence continuous on $\Delta(C)$ even on boundary faces), satisfy $0 \le q_v^Z \le p_Z \le A_v^Z \le 1$, and satisfy $\sum_{j : L_v(j)\subseteq S} P_j = q_v^Z$, so the left-hand side of~\eqref{eq:cut-cover} is exactly $\EE[q_v^Z]$. Identifying a candidate set with the union of its blocks on $[0,1]$, up to endpoints $Z$ lies in $[q_v^Z, 1]$ and contains $[A_v^Z, 1]$. Summing $P_j B_j(P,\theta) = 0$ over $Z$ and $S$ separately shows that balance implies
\begin{equation}\label{eq:balance-sets}
  \EE\int_Z f_v = \EE\int_S f_v = 0.
\end{equation}
The row $S = \varnothing$ in~\eqref{eq:cut-cover} is vacuous.

For $1 \le T \le T_0$, define the continuous, nonnegative, nondecreasing potential
\[
  W_T(y) = \begin{cases} 0, & y \le C, \\ C - y - T f(y), & y > C. \end{cases}
\]
Because $f(1) = -1$ and $T \ge 1$, we have $W_T(1) = C - 1 + T \ge C$. For a fixed root $o\in C$, let $s_v^o = l_{vo}$ be the coordinate just before $o$'s block on ballot $v$. Since $f_v$ is nonincreasing, $f_v(s_v^o)$ dominates the block mean of $o$ (including when $P_o = 0$), so balance gives $\EE[f_v(s_v^o)] \ge 0$. Moreover, $o\in Z$ implies $s_v^o \ge q_v^Z$.

Given any convex combination $W = \sum_\alpha \mu_\alpha W_{T_\alpha}$ of potentials $W_T$ ($1\le T\le T_0$) chosen for root $o$ (independently of $S$), cap it by $N_W(y) = \min\{C, W(y)\}$ and assign to each candidate $k$'s block on ballot $v$ the cut weight $w_{vk}^o = N_W(r_{vk}) - N_W(l_{vk})$. Since $N_W(0) = 0$ and $N_W(1) = C$, the total cut weight is $\sum_k w_{vk}^o = C$. A cut at point $y\in [0,1]$ crosses $S$ in~\eqref{eq:cut-cover} whenever $q_v^Z \le \min(y, s_v^o) < A_v^Z$ (apart from finitely many block endpoints of zero weight): if $y < s_v^o$, then $y \ge q_v^Z$ gives an unmarked candidate weakly below $y$ and $y < A_v^Z$ gives a marked candidate weakly above $y$; if $y \ge s_v^o$, the cut moves to $o\in Z$, and $s_v^o < A_v^Z$ supplies a marked candidate above $o$. Thus the crossing cut mass on ballot $v$ is at least $C - N_W(q_v^Z)$ if $A_v^Z > s_v^o$, and at least $N_W(A_v^Z) - N_W(q_v^Z)$ if $A_v^Z \le s_v^o$. By splitting cases on whether $W(q_v^Z)\ge C$ or $W(A_v^Z)\ge C$, any ballot quantity $Q_v$ bounded above by $C - W(q_v^Z)$ and, whenever $A_v^Z \le s_v^o$, by $W(A_v^Z) - W(q_v^Z)$, is automatically bounded by the capped crossing mass on ballot $v$.

Independently of the root $o$, define
\begin{equation}\label{eq:Dv-def}
  D_v(Z) = \min\bigl\{C - W_{T_0}(q_v^Z),\; W_1(A_v^Z) - W_1(q_v^Z)\bigr\} - q_v^Z.
\end{equation}
Because $W_T(y)$ and $W_T(A) - W_T(q)$ are nondecreasing in $T$ for $q \le A$, we have $q_v^Z + D_v(Z) \le C - W(q_v^Z)$ and $q_v^Z + D_v(Z) \le W(A_v^Z) - W(q_v^Z)$ for \emph{every} averaged potential $W$. Hence $\EE[D_v(Z)] \ge 0$ automatically certifies~\eqref{eq:cut-cover} for $S = C\setminus Z$ under any such $W$.

\begin{definition}[Dangerous set]\label{def:dangerous}
With respect to a lottery $P\in\Delta(C)$, a nonempty proper set $Z\subsetneq C$ with marked complement $S=C\setminus Z$ and mass $p_Z = P(S)$ is called \emph{dangerous} if $p_Z \in (0.64, 0.818)$ and $\EE[D_v(Z)] < 0$.
\end{definition}

We now show that all sets outside $(0.64, 0.818)$ are covered by a single root-averaged cut choice $W$ for each root $o$. Write $L(p) = F(p) - F(1) = -\int_p^1 f(x)\,dx$. For the \emph{small regime} $0 < p \le 0.64$, take $(a(p), b(p))$ from the second table of Appendix~\ref{app:tables} and set $k_v = -\int_S f_v$. For the \emph{large regime} $0.818 \le p < 1$, set $a(p) = b(p) = L(p)/p$ and $k_v = \int_Z f_v$. By~\eqref{eq:balance-sets}, $\EE[k_v] = 0$ in both regimes.

For any $z \ge A_v^Z$, define the two rearrangement upper bounds on $k_v$ (writing $q = q_v^Z$ locally):
\begin{equation}\label{eq:K-bounds}
\begin{aligned}
  K_-(q,z) &= F(z - p + q) - F(q) - F(z), \\
  K_g(q,z) &= G(z - p + q) - G(q) + G(1) - G(z).
\end{aligned}
\end{equation}
In the small regime, $f_v \ge f$ and $S$ contains $[0,q]$ and has remaining mass $p-q$ inside $[q,z]$; since $f$ is nonincreasing, sliding that remaining mass right to $[z-p+q,z]$ minimizes $\int_S f$, giving $k_v = -\int_S f_v \le K_-(q,z)$. In the large regime, $f_v \le g$ and $Z$ contains $[z,1]$ and has remaining mass $z-p$ inside $[q,z]$; sliding that remaining mass left to $[q, z-p+q]$ maximizes $\int_Z g$, giving $k_v = \int_Z f_v \le K_g(q,z)$. Let $K(q,z)$ denote $K_-(q,z)$ in the small regime and $K_g(q,z)$ in the large regime.

On the small regime $0 < p \le 0.64$, the certificate in Section~\ref{sec:cert} verifies $0 < a \le b \le a + p$ and
\begin{equation}\label{eq:small-price}
  F(p) \ge a p, \qquad
  F(p) - a p \ge b g(x) + a(x-C) \quad (p \le x \le C), \qquad
  r \ge T_0 a \quad (p \ge C).
\end{equation}
At each price knot $p_j$, define $M(p_j) = \max_{x\in [0,C]} (b(p_j)g(x) + a(p_j)(x-C))$, and extend $M(p)$ piecewise linearly between price knots. Evaluating at $x=C$ shows $M \ge 0$, and affinity in $(a,b)$ shows $b(p)g(x)+a(p)(x-C) \le M(p)$ for all $p\in [0,0.64]$ and $x\in [0,C]$. On the large regime $0.818 \le p < 1$, set $M(p) = 0$; here $0 < a \le r$ because $L(p) \le p r$ (verified by~\eqref{eq:z1-test} and scalar checks). The certificate further verifies, for $0 \le q \le p$:
\begin{equation}\label{eq:z1-test}
  K(q,1) + M(p) \le a(C - q) \qquad (q \le C),
\end{equation}
and for every score knot $z$ with $\max(C,p) \le z \le 1$,
\begin{equation}\label{eq:z-test}
  K(q,z) + a z + b f(z) \le
  \begin{cases}
    a(C-q), & q \le C, \\
    b f(q), & q > C.
  \end{cases}
\end{equation}

\begin{lemma}[Coverage of non-special masses]\label{lem:ordinary-masses}
Suppose $(P,\theta)$ is balanced and satisfies~\eqref{eq:ballot-score}. Then for each root $o\in C$ there exists a convex combination $W^o$ of the potentials $\{W_T : 1\le T\le T_0\}$ such that~\eqref{eq:cut-cover} holds with total weight $C$ for every $S\subseteq C\setminus\{o\}$ with $P(S) \notin (0.64, 0.818)$, and also for every $S$ with $P(S) \in (0.64, 0.818)$ whose complement $Z = C\setminus S$ is not dangerous.
\end{lemma}

\begin{proof}
First,~\eqref{eq:z-test} extends from score knots to all $z \in [\max(C,p), 1]$: on each affine piece of $f$ above $C$, the $z$-derivative of $K(q,z)$ equals $\psi(z-p+q) - \psi(z)$ (for $\psi=f$ or $g$), which is nondecreasing in $z$ because the slope of $\psi$ at the earlier argument $z-p+q$ is at least its slope at $z > C$ (recall $f=g$ above $C$ has nonincreasing slopes $\le -1$, while slopes below $C$ lie in $[-1,0]$). Thus the left-hand side of~\eqref{eq:z-test} is convex in $z$ on each knot interval. At the endpoints:
\begin{itemize}
  \item $z = C \ge p$: $K(q,C) \le -F(q) \le -a q$ by concavity of $F$ on $[0,C]$ and $F(p)\ge ap$ in~\eqref{eq:small-price};
  \item $z = p > C$: $K(q,p) = -F(p) \le -a p$ (small) or $-L(p) = -a p$ (large), and $f(p)\le \min(0,f(q))$;
  \item $z = 1$: for $q\le C$,~\eqref{eq:z1-test} and $a\le b$ give~\eqref{eq:z-test}. For $q>C$, $K_g(q,1) = \int_q^{q+r} g \le r f(q) - r^2/2$ since $g=f$ above $C$ has slope $\le -1$, and $K_-(q,1) = K_g(q,1) + d \le r f(q)$ as $r\ge 0.36$ gives $r^2/2 > d$; then $a - b + (r-b)f(q) \le 0$ holds at $f(q)\in\{0,-1\}$ by $a\le b$ and $a\le r$.
\end{itemize}

Now fix root $o$ and write $s = s_v^o$. On any ballot with $s < C$, set $T_v = (C-s)/f_v(s) \in [1, T_0]$ (valid by $0 < f_v(s) \le C-s$ and $T_0 f_v(s) \ge T_0 f(s) \ge C-s$, using monotonicity of $f(x)/(C-x)$ and $T_0 f(0)\ge C$). On ballots with $s \ge C$, let $T \in [1,T_0]$ be arbitrary. For any set $Z$ in the small or large regime, define
\[
  u = \begin{cases} (b/a - T)_+, & \text{small regime}, \\ (T - r/a)_+, & \text{large regime}, \end{cases}
  \qquad
  Q_v(T) = q + \frac{k_v}{a} + u\,f_v(s),
\]
using $T = T_v$ when $s < C$. We claim that
\begin{equation}\label{eq:Q-bounds}
  Q_v(T) \le C - W_T(q), \qquad\text{and}\qquad Q_v(T) \le W_T(A) - W_T(q) \quad \text{whenever } A \le s.
\end{equation}
We check all four cases (writing $A = A_v^Z$):
\begin{enumerate}
  \item \emph{$s < C$, first bound.} Here $q \le s < C$, so $W_T(q) = 0$. In the small regime, $a u f_v(s) = (b f_v(s) - a(C-s))_+ \le M(p)$, so~\eqref{eq:z1-test} gives $Q_v(T_v) \le C$. In the large regime,~\eqref{eq:z1-test} suffices if $u=0$; if $u > 0$, then $r/a < T_v$, and since $f_v(y)/(C-y)$ is nondecreasing on $[0,C)$, we get $f_v(q) - f_v(s) \le (s-q)/T_v$. Combining with $k_v \le r f_v(q)$ gives $Q_v(T_v) \le q + T_v f_v(q) - (T_v - r/a)(f_v(q)-f_v(s)) \le s + T_v f_v(s) = C$.
  \item \emph{$A \le s < C$, second bound.} Here $p \le A \le s < C$, so the small regime applies and $W_T(A) = W_T(q) = 0$. Since $S\setminus [0,q] \subseteq [q,s]$ has length $p-q$, $k_v \le -F(q) - (p-q)f_v(s)$, so $a Q_v(T_v) \le a q - F(q) - (p-q)f_v(s) + a u f_v(s)$, which is convex in $q\in [0,p]$. At $q=0$ it is at most $(a u - p)f_v(s) \le (b - a - p)f_v(s) \le 0$. At $q=p$ it is $ap - F(p) + (b f_v(s) - a(C-s))_+ \le 0$ by~\eqref{eq:small-price}. Hence $Q_v(T_v) \le 0$.
  \item \emph{$s \ge C$, first bound.} Since $f_v(s) \le 0$, if $q \le C$ then~\eqref{eq:z1-test} gives $Q_v(T) \le C$. If $q > C$, then $k_v \le r f(q) \le 0$ (as $r^2/2 > d$ in the small regime) and $r/a + u \ge T$ (using $r \ge T_0 a$ when $p\ge C$ in the small regime, and the definition of $u$ in the large regime), giving $Q_v(T) \le q + (r/a)f(q) + u f(q) \le q + T f(q) = C - W_T(q)$.
  \item \emph{$A \le s$ and $s \ge C$, second bound.} If $A \le C$, then $p\le A\le C$ (small regime), $k_v \le -F(q) \le -aq$, and $u f_v(s) \le 0$, giving $Q_v(T) \le 0$. If $A > C$, apply~\eqref{eq:z-test} at $z=A$ together with $f_v(s) \le f(A) \le 0$. For $q \le C$, $T + u \ge b/a$ (from $u=(b/a-T)_+$ in the small regime, and $T \ge 1 = b/a$ in the large regime) yields $Q_v(T) \le C - A - T f(A) = W_T(A)$. For $q > C$, we need $(T+u)f(A) - T f(q) \le (b/a)(f(A)-f(q))$; if $T \ge b/a$ this follows from $f(A) \le f(q) \le 0$ and $u\ge 0$, while if $T < b/a$ we are in the small regime where $T+u = b/a$ and $(b/a-T)f(q) \le 0$.
\end{enumerate}

At $p = 0$, take $Q_v = u = 0$. At $p = 1$ (so $A=1$, $q \le s$), take $u = T$ and $Q_v(T) = q + T f_v(s)$: the first bound in~\eqref{eq:Q-bounds} follows from $q \le s$ and $T_v f_v(s) = C-s$ if $s < C$, from $f_v(s)\le 0$ if $q \le C \le s$, and from $f_v(s)\le f(q)$ if $C < q \le s$; since $W_T(1)\ge C$, it implies the second bound as well.

Now define $W^o$ by averaging $W_{T_v}$ over ballots with $s_v^o < C$ using weights proportional to $f_v(s_v^o) > 0$ (if no ballot has $s_v^o < C$, set $W^o = W_1$). This $W^o$ depends only on the root $o$, not on $S$. For each set $Z$, let $\bar u$ be the average of $u(T_v)$ with those same weights (or $\bar u = u(1)$ if no ballot has $s_v^o < C$). On ballots with $s_v^o < C$, all potential arguments needed in~\eqref{eq:Q-bounds} lie in $[0,C]$ where every $W_T$ vanishes, so retaining $Q_v(T_v)$ satisfies~\eqref{eq:Q-bounds} with $W^o$. On ballots with $s_v^o \ge C$, averaging~\eqref{eq:Q-bounds} over $T_v$ yields the same bounds for $q + k_v/a + \bar u f_v(s_v^o)$ with $W^o$. By definition of the averaging weights, the expected root adjustment equals $\bar u\,\EE[f_v(s_v^o)] \ge 0$, and $\EE[k_v] = 0$, so the expected covered demand is at least $\EE[q_v^Z]$. Finally, for $p_Z \in (0.64,0.818)$ with $Z$ not dangerous,~\eqref{eq:Dv-def} covers $\EE[q_v^Z]$ directly under the very same $W^o$.
\end{proof}

\section{The special interval and band-dependent exposure}\label{sec:special}

Throughout $p \in I = [0.64, 0.818]$, define the two price rates and interior floor
\[
  a(p) = \frac{L(p)}{p}, \qquad t_+(p) = \frac{H-d}{p}, \qquad a^+(p) = a(p) + t_+(p),
\]
\[
  e(p) = \min\bigl\{0.0086,\; 0.0014 + 0.12(p - 0.64)\bigr\}.
\]
Both $a$ and $a^+$ are strictly decreasing on $I$ because $a'(p) = (f(p)-a(p))/p < 0$ and $(a^+)'(p) = (f(p)-a^+(p))/p < 0$. The scalar verification checks $a(p) \ge 0.123$ and $r = 1-p \ge T_0 a(p)$ on $I$.

For any \emph{nonincreasing} score function $\psi : [0,1]\to\RR$ with primitive $\Psi(x) = \int_0^x \psi(t)\,dt$, define
\[
  K_\psi(q,z) = \Psi(z - p + q) - \Psi(q) + \Psi(1) - \Psi(z).
\]
By the exact same leftward rearrangement used for $K_g$ in~\eqref{eq:K-bounds}, whenever $\psi$ is nonincreasing and $z \ge A_v^Z$ we have $\int_Z \psi \le K_\psi(q_v^Z, z)$. Define also
\[
  R(q,z) = \begin{cases} C - q - z - f(z), & q \le C, \\ f(q) - z - f(z), & q > C, \end{cases}
  \qquad
  S_\psi(q) = a(p)(C-q) - \int_q^{q+r} \psi(x)\,dx.
\]
Writing $D = D_v(Z)$, $q = q_v^Z$, $A = A_v^Z$ locally, observe that since $z + f(z)$ decreases to $0$ on $[C,1]$, we have $D = R(q,A)$ for $q \le C$ and $D = \min\{T_0 f(q),\, R(q,A)\}$ for $q \ge C$; the two formulas agree at $q = C$.

The bivariate Bernstein verification in Section~\ref{sec:cert} certifies the following local inequalities on $I = [0.64, 0.818]$:
\begin{itemize}
  \item For $0 \le q \le C$ and every score knot $z$ with $p \le z < 1$ above $C$:
  \begin{equation}\label{eq:spec-11}
  \begin{aligned}
    (a - t) R(q,z) - K_g(q,z) &\ge e(p) && (t \in \{0,\, 0.006\}), \\
    a^+ R(q,z) - K_g(q,z) &\ge d && (p \le 0.790).
  \end{aligned}
  \end{equation}
  \item For $0 \le q \le C$ at $z = 1$:
  \begin{equation}\label{eq:spec-12}
  \begin{aligned}
    S_f(q) &\ge 0, \\
    S_f(q) + t_+(C-q) &\ge d && (p \le 0.790), \\
    S_{f+\delta h}(q) &\ge 0 && (p \ge 0.790).
  \end{aligned}
  \end{equation}
  \item For $C \le q \le p$ and every score knot $z$ with $p \le z \le 1$:
  \begin{equation}\label{eq:spec-13}
    a R(q,z) - K_g(q,z) \ge 0.006(p + R(q,z)) + 0.005(p - q).
  \end{equation}
\end{itemize}

At the moving left endpoint $z = p$, we have $K_f(q,p) = K_g(q,p) = -L(p) = -ap$. For $q \le C$, $p + R(q,p) \ge p - C$, so $a(p + R(q,p)) \ge 0.123(0.64 - C) > 0.0086$ and also exceeds $H$. When $R(q,p) \le 0$, subtracting $0.006 R(q,p)$ only increases the left-hand side of~\eqref{eq:spec-11}; when $R(q,p) > 0$, $(a-0.006)R(q,p) + L(p) \ge L(p) > 0.0086$. For $a^+$, $a^+ R(q,p) + L(p) = a(p+R(q,p)) + t_+ R(q,p) \ge H - p t_+ = d$ since $R(q,p) \ge -p$. For $q \ge C$, $p + R(q,p) = f(q) - f(p) \ge p - q$ absorbs both right-hand terms of~\eqref{eq:spec-13} because $a \ge 0.123 > 0.011$. By the convexity argument of Lemma~\ref{lem:ordinary-masses}, every slack in~\eqref{eq:spec-11} and~\eqref{eq:spec-13} is concave in $z$ between score knots. Consequently~\eqref{eq:spec-11} holds for all $z \in [p, z_0]$ (where $z_0 = 0.94$ is the last interior score knot) and all $t\in [0, 0.006]$, and on $[z_0, 1]$ we may take the minimum of the endpoint bounds at $z_0$ and $1$ using the same score function and price coefficient.

\begin{lemma}[High-placement lower bounds]\label{lem:high-place}
For $p \in I$ and any ballot with $q = q_v^Z \ge C$,
\begin{equation}\label{eq:high-14}
  a D - \int_Z f_v \ge 0.006(p + D) + 0.005(p - q), \qquad p + D \ge 0.
\end{equation}
Consequently, for every $w \ge 1$ and $t \in [0, 0.006]$,
\begin{equation}\label{eq:high-15}
  E_Z := (w a - t) D - \int_Z \bigl[f + (w-1)g\bigr] \ge p t + 0.005(p - q).
\end{equation}
\end{lemma}

\begin{proof}
Since $q \ge C > 0.21$, $f = g = f_v$ throughout $Z$. If $D = R(q,A)$, then $R(q,A) = W_1(A) - W_1(q) - q \ge -q \ge -p$, and~\eqref{eq:spec-13} yields~\eqref{eq:high-14}. If $D = T_0 f(q)$, then $p + D \ge 0.64 + T_0 f(0.818) > 0$, and using $r \ge T_0 a$ and slope $\le -1$ above $C$,
\[
  a T_0 f(q) - \int_Z f_v \ge (T_0 a - r) f(q) + \frac{r^2}{2} \ge \frac{0.182^2}{2} > 0.011 \ge 0.006(p + D) + 0.005(p - q).
\]
For~\eqref{eq:high-15}, since $f = g$ on $Z$, subtracting $p t + 0.005(p-q)$ from $E_Z$ leaves at least $(0.006 w - t)(p + D) + 0.005(w - 1)(p - q) \ge 0$ by~\eqref{eq:high-14}.
\end{proof}

\subsection{Band decomposition and paying for exposure}\label{sec:exposure}

Partition $I = [0.64, 0.818]$ into $712$ closed bands $[p_i, p_{i+1}]$ of width $1/N$, where $N = 4000$, $p_i = i/N$, $r_i = 1 - p_i$, and $2560 \le i \le 3271$. (At a shared boundary $p_i$, either adjacent band may be used with its own certified bounds.) For each band $i$, define the clipping threshold
\[
  B_i = \min\left\{0.55,\; \frac{1}{N}\left\lfloor N\left(C - \frac{a^+(p_i)(z_0 + f(z_0)) - L(z_0)}{1 - z_0}\right)\right\rfloor\right\}, \qquad z_0 = 0.94.
\]
The verifier checks $0.45 \le B_i \le 0.55$ (on which $f(x) = g(x) = C-x$) and
\begin{equation}\label{eq:clip-16}
  \alpha\bigl(z + f(z)\bigr) - L(z) \le (1 - z) f(B_i)
  \qquad (z_0 \le z \le 1,\; 0 \le \alpha \le a^+(p)),
\end{equation}
which follows from checking $z = z_0$ at $\alpha = a^+(p_i) \ge a^+(p)$, since both sides vanish at $z=1$ and the left-hand side is convex on the last affine score piece $[z_0, 1]$.

For any cutoff $B \in [0.45, B_i]$ and nonincreasing score $\psi \in \{f,g\}$, define the clipped score $\psi_B(x) = \psi(\min(x,B))$. On any ballot with $q < C$ and $A \ge z_0$, the terminal interval $[A,1] \subseteq Z$ gains $(1-A)f(B) + L(A) \ge \alpha(A+f(A)) = \alpha(C - q - D)$ under clipping by~\eqref{eq:clip-16}, while clipping elsewhere only increases the score, yielding
\begin{equation}\label{eq:clip-17}
  \int_Z \psi + \alpha(C - q - D) \le \int_Z \psi_B.
\end{equation}
Moreover, if $q + r \le B_i$ and at least mass $\xi$ of $Z$ lies in $[0.55, 1]$, then removing mass $\xi$ from $[0.55,1]$ (which earns $\xi f(B_i)$ under $\psi_{B_i}$) leaves mass $r-\xi$ earning at most $\int_q^{q+r-\xi} \psi(x)\,dx$, while the discarded tail $[q+r-\xi, q+r]$ has score at least $\psi(q+r)$; hence
\begin{equation}\label{eq:clip-18}
  \int_Z \psi_{B_i} \le \int_q^{q+r} \psi(x)\,dx - \xi\bigl[\psi(q+r) - f(B_i)\bigr].
\end{equation}

In Section~\ref{sec:cert}, the exact mesh computation produces for every band $i$ a rational exposure threshold $\rho_i \in [1/N,\, 0.009]$ (in fact $1 \le N\rho_i \le 29$) such that on \emph{every} ballot with $q < C$ and at least mass $\rho_i$ of $Z$ in $[0.55, 1]$,
\begin{equation}\label{eq:exp-19}
  a D \ge \int_Z g, \qquad\text{and}\qquad a^+ D \ge d + \int_Z g \quad (p < 0.790).
\end{equation}
Indeed, for $A \le z_0$ this follows from~\eqref{eq:spec-11}; for $A > z_0$ and $q \ge 0.21$ it follows from~\eqref{eq:spec-11}--\eqref{eq:spec-12} because $g = f$ on $[0.21, 1]$; and for $A > z_0$ and $q \le 0.21$ the mesh test supplies the required gain in~\eqref{eq:clip-17}--\eqref{eq:clip-18} at every deficient mesh cell. Even \emph{without} any exposure, concavity between $z_0$ and $1$ together with~\eqref{eq:spec-11}--\eqref{eq:spec-12} gives, for every ballot with $q < C$,
\begin{equation}\label{eq:noexp-20}
  a D \ge \int_Z f, \qquad\text{and}\qquad
  \begin{cases}
    a^+ D \ge d + \int_Z f, & p < 0.790, \\
    a D \ge \int_Z (f + \delta h), & p \ge 0.790.
  \end{cases}
\end{equation}
(For the final inequality, the interior knot $z_0$ bounds $K_{f+\delta h}$ above by $K_g$ via~\eqref{eq:spec-11}, while $z=1$ uses the third line of~\eqref{eq:spec-12}.) Table~\ref{tab:sample-bands} displays sample band parameters certified by \texttt{verify\_distortion\_ub.py}.

\begin{table}[t]
\centering
\caption{Sample certified band parameters across $I = [0.64, 0.818]$ ($N = 4000$).}
\label{tab:sample-bands}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Band left endpoint $p_i$ & Cutoff $N B_i$ & Exposure threshold $N\rho_i$ & Weight $100 w_i$ \\
\midrule
$0.64000$ & $1883$ & $11$ & $100$ \\
$0.70000$ & $2200$ & $29$ & $100$ \\
$0.74725$ & $2200$ & $26$ & $100$ \\
$0.78925$ & $2200$ & $13$ & $111$ \\
$0.80000$ & $2200$ & $8$  & $175$ \\
$0.81775$ & $2200$ & $1$  & $340$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Coupled two-price fixed-point equilibrium}\label{sec:fixedpoint}

The bridge between the exposure inequalities~\eqref{eq:exp-19}--\eqref{eq:noexp-20} and the existence of a balanced lottery with no dangerous set is the following overlap property, proved in Section~\ref{sec:overlap}.

\begin{proposition}[Dangerous-set overlap]\label{prop:overlap}
For any balanced pair $(P,\theta)$ satisfying~\eqref{eq:ballot-score}, if $Z_1, Z_2 \subsetneq C$ are dangerous sets whose complement masses lie in bands $i, j$ respectively, then
\begin{equation}\label{eq:overlap-21}
  P(Z_1 \cap Z_2) > \max(\rho_i, \rho_j).
\end{equation}
\end{proposition}

Assuming Proposition~\ref{prop:overlap} for the moment, we construct $(P,\theta)$ via a continuous simplex fixed point.

\begin{theorem}[Existence of a balanced danger-free lottery]\label{thm:fixedpoint}
For every finite election $E$, there exists a balanced pair $(P,\theta)$ satisfying~\eqref{eq:ballot-score} that admits no dangerous set.
\end{theorem}

\begin{proof}
For any lottery $P\in\Delta(C)$ and every nonempty proper subset $Z \subsetneq C$, recall that $S = C\setminus Z$ has marked mass $p = P(S)$ and unmarked mass $P(Z) = 1 - p$, and that $q_v^Z = \min_{i\in Z} l_{vi}$ and $A_v^Z = \max_{j\in S} r_{vj}$ retain every candidate (including zero-mass candidates) and hence vary linearly and continuously with $P$. Define the danger weight
\[
  \lambda_Z(P) = (p - 0.64)_+\,(0.818 - p)_+\,\bigl(-\EE[D_v(Z)]\bigr)_+ \ge 0.
\]
For each set $Z$ and ballot $v$, define the continuous high-placement ramp
\[
  b_v^Z = \begin{cases}
    0, & q_v^Z \le 0.55, \\
    \dfrac{q_v^Z - 0.55}{C - 0.55}, & 0.55 < q_v^Z < C, \\
    1, & q_v^Z \ge C,
  \end{cases}
\]
and its mean $m_Z = \EE[b_v^Z] \in [0,1]$. Define the ballot response $\theta_v^Z$ and baseline level $\beta_Z$ by
\[
  \theta_v^Z = \begin{cases}
    \delta\, b_v^Z / m_Z, & m_Z \ge \delta, \\
    \beta_Z + (1 - \beta_Z) b_v^Z, & m_Z < \delta,
  \end{cases}
  \qquad
  \beta_Z = \begin{cases}
    \dfrac{(\delta - m_Z)_+}{1 - m_Z}, & m_Z < 1, \\
    0, & m_Z = 1.
  \end{cases}
\]
At $m_Z = 0$ the second branch gives $\theta_v^Z \equiv \delta$; at $m_Z = \delta$ both branches equal $b_v^Z$; and at $m_Z = 1$ the first branch is finite. For every $P$, $\theta_v^Z \in [0,1]$ is continuous in $P$ and satisfies $\EE[\theta_v^Z] = \delta$. For any regularization parameter $\varepsilon > 0$, define the continuous ballot weight vector
\[
  \theta_v^{(\varepsilon)}(P) = \frac{\varepsilon\delta + \sum_Z \lambda_Z(P)\,\theta_v^Z}{\varepsilon + \sum_Z \lambda_Z(P)}.
\]
Then $0 \le \theta_v^{(\varepsilon)}(P) \le 1$ and $\EE[\theta_v^{(\varepsilon)}(P)] = \delta$.

Since each aggregate score $B_j^{(\varepsilon)}(P) = \EE\bigl[\int_0^1 (f + \theta_v^{(\varepsilon)}(P)h)(l_{vj} + t P_j)\,dt\bigr]$ is continuous on $\Delta(C)$ (including across faces where $P_j = 0$), the map $T_\varepsilon : \Delta(C) \to \Delta(C)$ defined by
\[
  \bigl(T_\varepsilon(P)\bigr)_j = \frac{P_j + (-B_j^{(\varepsilon)}(P))_+}{1 + \sum_{i\in C}(-B_i^{(\varepsilon)}(P))_+}
\]
is continuous. We claim $T_\varepsilon$ has a fixed point $P^{(\varepsilon)} \in \Delta(C)$. Indeed, for self-containedness, Brouwer's fixed-point theorem on the $(m-1)$-simplex follows from repeated barycentric subdivision: if a continuous map $T$ has no fixed point, label each vertex $x$ of the $k$-th barycentric subdivision by an index $j$ with $x_j > (T(x))_j$ (which exists since $\sum_i x_i = \sum_i (T(x))_i = 1$, and forces $x_j > 0$, so $j$ belongs to the face containing $x$). Counting incidences between $(m-1)$-simplices and $(m-2)$-facets carrying labels $\{1,\dots,m-1\}$: interior facets count twice, and by induction on dimension an odd number of boundary facets (lying solely in the face opposite vertex $m$) carry those labels; hence an odd number of $(m-1)$-simplices carry all $m$ labels. Because barycenters of nested faces contract diameters by at most $(m-1)/m$ per subdivision, a convergent subsequence of fully labeled simplices yields a point $x^*$ with $x_j^* \ge (T(x^*))_j$ for all $j$, hence $T(x^*) = x^*$.

At the fixed point $P^{(\varepsilon)}$, we have $P_j^{(\varepsilon)}\sum_i (-B_i^{(\varepsilon)})_+ = (-B_j^{(\varepsilon)})_+$ for all $j$. If the sum of negative parts were strictly positive, every supported candidate would have $B_j^{(\varepsilon)} < 0$, contradicting $\sum_j P_j^{(\varepsilon)} B_j^{(\varepsilon)} = 0$. Therefore $(P^{(\varepsilon)}, \theta^{(\varepsilon)}(P^{(\varepsilon)}))$ is balanced and satisfies~\eqref{eq:ballot-score}.

Pass to a convergent subsequence $(P^{(\varepsilon)}, \theta^{(\varepsilon)}) \to (P, \theta)$ as $\varepsilon \downarrow 0$. By joint continuity, $(P, \theta)$ is balanced and satisfies~\eqref{eq:ballot-score}. Suppose toward a contradiction that $P$ admits at least one dangerous set. Then $\sum_Z \lambda_Z(P) > 0$, so the $\varepsilon$ term vanishes in the limit and $\theta_v$ is a convex combination of the responses $\theta_v^Z$ over dangerous sets $Z$ alone, with strictly positive normalized weights $\mu_Z = \lambda_Z(P) / \sum_{Z'} \lambda_{Z'}(P)$. Write $\bar\beta = \sum_Z \mu_Z \beta_Z$.

Notice that for \emph{any} dangerous set $Z$ (say in band $i$), on every ballot $v$ with $\theta_v > \bar\beta$ some contributing dangerous set $Z'$ (in band $j$) must have $\theta_v^{Z'} > \beta_{Z'}$, which implies $b_v^{Z'} > 0$ and hence $q_v^{Z'} > 0.55$, meaning $Z'$ lies entirely in $[0.55, 1]$. By Proposition~\ref{prop:overlap}, $P(Z \cap Z') > \max(\rho_i, \rho_j) \ge \rho_i$, so at least mass $\rho_i$ of $Z$ lies in $[0.55, 1]$ on ballot $v$, and thus~\eqref{eq:exp-19} applies on low placements ($q_v^Z < C$) of such ballots.

\emph{Case 1: $\bar\beta = 0$.} Pick any dangerous set $Z$ (in band $i$). On ballots with $\theta_v > 0$,~\eqref{eq:exp-19} gives $a D_v(Z) \ge \int_Z g \ge \int_Z f_v$ when $q_v^Z < C$. On ballots with $\theta_v = 0$,~\eqref{eq:noexp-20} gives $a D_v(Z) \ge \int_Z f = \int_Z f_v$ when $q_v^Z < C$. On ballots with $q_v^Z \ge C$,~\eqref{eq:high-14} gives $a D_v(Z) \ge \int_Z f_v$. Taking expectations and using~\eqref{eq:balance-sets} gives $a\,\EE[D_v(Z)] \ge 0$, contradicting that $Z$ is dangerous.

\emph{Case 2: $\bar\beta > 0$.} Choose a contributing dangerous set $Z$ maximizing $\beta_Z$, and abbreviate $\beta = \beta_Z \ge \bar\beta > 0$ and $m = m_Z < \delta$ (so $\beta = (\delta - m)/(1 - m) \le \delta$). On every ballot with $\theta_v > \bar\beta$,~\eqref{eq:exp-19} applies on low placements. On every ballot with $\theta_v \le \bar\beta$, we have $\theta_v \le \beta \le \delta$.
\begin{itemize}
  \item If $p_Z \ge 0.790$, then on low placements with $\theta_v \le \bar\beta \le \delta$, the third line of~\eqref{eq:noexp-20} gives $a D_v(Z) \ge \int_Z(f + \delta h) \ge \int_Z f_v$, while~\eqref{eq:exp-19} covers $\theta_v > \bar\beta$ and~\eqref{eq:high-14} covers $q_v^Z \ge C$. Taking expectations again gives $a\,\EE[D_v(Z)] \ge 0$, a contradiction.
  \item If $p_Z < 0.790$, apply the \emph{second price} $a^+ = a + t_+$. On any low placement ($q_v^Z < C$), if $\theta_v > \bar\beta$ then~\eqref{eq:exp-19} gives $a^+ D_v(Z) - \int_Z f_v \ge d$; if $\theta_v \le \bar\beta \le \beta$ then~\eqref{eq:noexp-20} gives
  \[
    a^+ D_v(Z) - \int_Z f_v = a^+ D_v(Z) - \int_Z f - \theta_v \int_Z h \ge d - \beta H = \frac{(H-d)m}{1-m}
  \]
  (which is also at most $d$, so it holds on all low placements). On any high placement ($q_v^Z \ge C$),~\eqref{eq:high-14} gives $a D_v(Z) \ge \int_Z f_v$ and $D_v(Z) \ge -p_Z$, whence
  \[
    a^+ D_v(Z) - \int_Z f_v \ge t_+ D_v(Z) \ge -p_Z t_+ = -(H - d).
  \]
  Let $x = \PP(q_v^Z \ge C)$; since $b_v^Z = 1$ whenever $q_v^Z \ge C$, we have $x \le \EE[b_v^Z] = m < \delta < 1$. Taking expectations yields
  \[\begin{aligned}
    a^+\,\EE[D_v(Z)] &= \EE\left[a^+ D_v(Z) - \int_Z f_v\right] \\
    &\ge (1 - x)\frac{(H-d)m}{1-m} - x(H-d) = \frac{(H-d)(m-x)}{1-m} \ge 0,
  \end{aligned}\]
  contradicting $\EE[D_v(Z)] < 0$.
\end{itemize}
Thus no dangerous set can exist in the limit $(P,\theta)$.
\end{proof}

\section{Overlap of two dangerous sets and exact rational certification}\label{sec:overlap}

We now prove Proposition~\ref{prop:overlap} and detail the exact rational certification completing Theorem~\ref{thm:main-ub}.

\subsection{Proof of Proposition~\ref{prop:overlap}}\label{sec:overlap-proof}

Suppose toward a contradiction that two dangerous sets $Z_1, Z_2 \subsetneq C$ lie in bands $i \le j$ and have intersection mass $\sigma = P(Z_1 \cap Z_2) \le \max(\rho_i, \rho_j)$. (Notice that if $Z_1$ and $Z_2$ coincide up to zero-mass candidates, then $\sigma = r_1 \ge 0.182 > 0.009 \ge \max(\rho_i,\rho_j)$, so the hypothesis is impossible.) Split $[0, \max(\rho_i, \rho_j)]$ at whichever of the interior breakpoints $\{1/N, 4/N, 12/N, 24/N\}$ lie strictly below $\max(\rho_i, \rho_j)$, and choose a closed bracket $[\ell, u]$ from this partition containing $\sigma$. Throughout this section, call a placement of $Z_k$ \emph{low} if $q_v^{Z_k} < C$ and \emph{high} otherwise (independently of any root).

Assign each band $i \in \{2560,\dots,3271\}$ a rational block weight $w_i \in [1, 3.40]$ by Table~\ref{tab:weights}. Given the bands $i, j$ and bracket $[\ell, u]$, Section~\ref{sec:cert} specifies two prices $t_1, t_2 \in [0, 0.006]$ depending only on $(i,j,\ell,u)$. For each block $k \in \{1,2\}$ (with actual complement mass $p^{(k)}$, unmarked mass $r^{(k)} = 1 - p^{(k)}$, rate $a^{(k)} = a(p^{(k)})$, weight $w^{(k)}$, and price $t_k$), let
\[
  E_k = (w^{(k)} a^{(k)} - t_k) D_v(Z_k) - \int_{Z_k} \bigl[f + (w^{(k)} - 1)g\bigr]
\]
be the quantity in~\eqref{eq:high-15}. By balance~\eqref{eq:balance-sets}, $\EE\int_{Z_k} f = -\EE[\theta_v\int_{Z_k} h]$ and $\EE\int_{Z_k} g = \EE[(1-\theta_v)\int_{Z_k} h] \ge 0$. Since $w^{(k)} a^{(k)} - t_k \ge 0.123 - 0.006 > 0$, danger of $Z_k$ implies $\EE[E_k] < \EE[\theta_v \int_{Z_k} h]$. Let $\cL$ denote the event that both $Z_1$ and $Z_2$ are placed low on ballot $v$. To reach a contradiction, it suffices to prove pointwise on every ballot $v$ that
\begin{equation}\label{eq:pair-22}
  E_1 + E_2 \ge d + 0.012\,u\,\one_{\cL}.
\end{equation}
Indeed, counting the union $Z_1 \cup Z_2$ once and the intersection $Z_1 \cap Z_2$ once more gives $\int_{Z_1} h + \int_{Z_2} h \le H + 0.012\,u\,\one_{\cL}$, because $h = 0$ on $[0.21, 1]$ so the intersection contributes nothing to $\int h$ whenever either placement is high ($q \ge C > 0.21$). Multiplying by $\theta_v \in [0,1]$, taking expectations, and using $\EE[\theta_v] = \delta = d/H$ gives $\EE[E_1 + E_2] < d + 0.012\,u\,\PP(\cL)$, contradicting~\eqref{eq:pair-22}.

\begin{table}[t]
\centering
\caption{Band-dependent block weights $w_i$ ($N = 4000$, $i \in \{2560,\dots,3271\}$).}
\label{tab:weights}
\small
\begin{tabular}{@{}lr@{\qquad\qquad}lr@{}}
\toprule
Band index $i$ & $100\,w_i$ & Band index $i$ & $100\,w_i$ \\
\midrule
$2560\text{--}3141$ & $100$ & $3216\text{--}3227$ & $205$ \\
$3142\text{--}3169$ & $100 + \lfloor(7(i-3142)+6)/10\rfloor$ & $3228\text{--}3239$ & $237$ \\
$3170\text{--}3199$ & $120 + i - 3170$ & $3240\text{--}3255$ & $274$ \\
$3200\text{--}3215$ & $175$ & $3256\text{--}3271$ & $340$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{One-block lower bounds.}
For a single block with weight $w \ge 1$, set $J_w = F + (w-1)G$ and
\[
  S_w^*(q) = w a(p)(C-q) - \bigl(J_w(q+r) - J_w(q)\bigr) = S_f(q) + (w-1) S_g(q).
\]
On any low placement ($q < C$), we claim
\begin{equation}\label{eq:one-block-23}
  E_Z \ge \min\bigl\{e(p),\; S_w^*(q) - t(C-q)\bigr\}.
\end{equation}
For $A \le z_0 = 0.94$, apply~\eqref{eq:spec-11} at $t/w \in [0, 0.006]$ and multiply by $w \ge 1$ (using $f + (w-1)g \le w g$); for $A \in [z_0, 1]$, interpolate the concave slack for the combined bound $K_f + (w-1)K_g$ between $z_0$ and $1$, whose endpoint at $1$ is $S_w^*(q) - t(C-q)$. Moreover, if the \emph{other} block is placed high, then at least mass $\ell \le \sigma$ of $Z$ lies above $C > 0.55$; hence whenever $q + r \le B_i$, applying~\eqref{eq:clip-17}--\eqref{eq:clip-18} with $\alpha = a - t/w$ and $g \ge f$ adds the mixed-placement exposure credit
\begin{equation}\label{eq:mixed-credit-24}
  w\ell\,\bigl[f(q+r) - f(B_i)\bigr]
\end{equation}
inside the second entry of~\eqref{eq:one-block-23}.

For each band $i$, Section~\ref{sec:cert} computes a certified lower bound $L_i(t, \ell)$ on the minimum over $q \in [0,C]$ of~\eqref{eq:one-block-23} augmented by~\eqref{eq:mixed-credit-24} wherever $q + r_i \le B_i$, and a lower bound $M_i(b, t)$ on~\eqref{eq:one-block-23} over $q \in [b, C]$ (without exposure credit); both are capped by $e(p_i)$. In particular $L_i(t,0)$ holds on every low placement. Define the common cutoff and shift thresholds
\[\begin{gathered}
  B = \min(B_i, B_j), \\
  b_1 = \min(0.28,\, 1 - p_j - 1/N - u,\, B - r_i), \qquad
  b_2 = \min(0.28,\, 1 - p_i - 1/N - u,\, B - r_j).
\end{gathered}\]
Since $p^{(1)} \in [p_i, p_i+1/N]$ and $p^{(2)} \in [p_j, p_j+1/N]$, we have $b_k \ge 0$, $b_k + r^{(k)} \le B$, and $b_k + \sigma \le r^{(l)}$ for $\{k,l\} = \{1,2\}$. Section~\ref{sec:cert} certifies the four pair inequalities
\begin{equation}\label{eq:pair-25}
\begin{aligned}
  p_i t_1 + L_j(t_2, \ell) &\ge d, & p_j t_2 + L_i(t_1, \ell) &\ge d, \\
  M_i(b_1, t_1) + L_j(t_2, 0) &\ge d + 0.012\,u, & M_j(b_2, t_2) + L_i(t_1, 0) &\ge d + 0.012\,u,
\end{aligned}
\end{equation}
together with the per-band integrated translation bound
\begin{equation}\label{eq:trans-26}
  w_i a(p_i + 1/N) - 0.006 \ge 0.009 + (w_i - 1)\Gamma_i,
  \qquad \Gamma_i := \max_{0 \le y \le 0.28} \bigl[g(y) - g(y + r_i)\bigr].
\end{equation}

\paragraph{Case analysis for~\eqref{eq:pair-22}.}
Fix a ballot $v$.
\begin{itemize}
  \item \emph{Exactly one block is high:} apply~\eqref{eq:high-15} to the high block and the first line of~\eqref{eq:pair-25} to the low block.
  \item \emph{Both blocks are high:} order the indices so $q_v^{Z_k} \le q_v^{Z_l}$. The union $Z_1 \cup Z_2$ lies inside $[q_v^{Z_k}, 1]$ and has mass $r^{(k)} + r^{(l)} - \sigma$, so $p^{(k)} - q_v^{Z_k} \ge r^{(l)} - \sigma \ge 0.182 - 0.009 = 0.173$. By~\eqref{eq:high-15}, the term $0.005(p^{(k)} - q_v^{Z_k}) \ge 0.000865 > d$ already proves~\eqref{eq:pair-22}, since all remaining terms are nonnegative.
  \item \emph{Both blocks are low, and either $q_v^{Z_k} \ge b_k$ or $A_v^{Z_k} \le z_0$ for some $k\in\{1,2\}$:} if $q_v^{Z_k} \ge b_k$, then $E_k \ge M_{i_k}(b_k, t_k)$ and $E_l \ge L_{i_l}(t_l, 0)$; if $A_v^{Z_k} \le z_0$, then~\eqref{eq:spec-11} gives $E_k \ge e(p^{(k)}) \ge e(p_{i_k}) \ge M_{i_k}(b_k, t_k)$ as well. In either case the second line of~\eqref{eq:pair-25} proves~\eqref{eq:pair-22}.
  \item \emph{Both blocks are low, $q_v^{Z_1} < b_1$, $q_v^{Z_2} < b_2$, and $A_v^{Z_1}, A_v^{Z_2} > z_0$:} order $\{k,l\} = \{1,2\}$ so that $q_k := q_v^{Z_k} \le q_l := q_v^{Z_l}$, and set $b = b_l$. Apply~\eqref{eq:clip-17} at the common cutoff $B$ to both blocks with $\alpha_k = a^{(k)} - t_k/w^{(k)}$ and $\alpha_l = a^{(l)} - t_l/w^{(l)}$, obtaining
  \[
    E_1 + E_2 \ge (w^{(k)} a^{(k)} - t_k)(C - q_k) + (w^{(l)} a^{(l)} - t_l)(C - q_l)
    - \sum_{m\in\{k,l\}} \int_{Z_m} \bigl[f_B + (w^{(m)} - 1) g_B\bigr].
  \]
  Write $r_k' = r^{(k)}, r_l' = r^{(l)}$. Count $Z_1 \cup Z_2$ once and $Z_1 \cap Z_2$ once more for $f_B$: the union starts at or after $q_k$ and has mass $r_k' + r_l' - \sigma$, while the intersection starts at or after $q_l$ and has mass $\sigma$, so
  \[
    \int_{Z_k} f_B + \int_{Z_l} f_B
    \le \int_{q_k}^{q_k + r_k'} f + \int_{q_k + r_k'}^{q_k + r_k' + r_l' - \sigma} f_B + \int_{q_l}^{q_l + \sigma} f.
  \]
  Here $q_k + r_k' < b_k + r_k' \le B$ and $q_l + \sigma < b + r_l' \le B$, so $f_B = f$ on the first and third integrals. Because $q_k + r_k' \ge b + \sigma$ and $b + r_l' \le B$, monotonicity of $f_B$ bounds the middle integral above by $\int_{b+\sigma}^{b+r_l'} f$. Shifting the third integral from $[q_l, q_l+\sigma]$ to $[b, b+\sigma]$ increases the negative score integral by at most $\sigma(b - q_l)$ because the slope of $f$ below $C$ lies in $[-1,0]$ and $b + \sigma \le B \le C$. Combining the middle and shifted third integrals gives $\int_b^{b+r_l'} f + \sigma(b - q_l)$.

  For the extra $(w^{(m)} - 1)\int_{Z_m} g_B$ terms, pack each block separately on its leftmost interval: $[q_k, q_k+r_k']$ for $k$ and $[q_l, q_l+r_l']$ for $l$. Translating the latter interval right from $q_l$ to $b$ decreases $\int_y^{y+r_l'} g$ at rate $g(y) - g(y + r_l') \le g(y) - g(y + r_{i_l}) \le \Gamma_{i_l}$ for $y \in [q_l, b] \subseteq [0, 0.28]$, so $\int_{q_l}^{q_l+r_l'} g \le \int_b^{b+r_l'} g + \Gamma_{i_l}(b - q_l)$. Since $a$ is decreasing, $t_l \le 0.006$, and $\sigma \le 0.009$, inequality~\eqref{eq:trans-26} ensures
  \[
    \bigl(w^{(l)} a^{(l)} - t_l\bigr)(b - q_l) \ge \bigl(\sigma + (w^{(l)} - 1)\Gamma_{i_l}\bigr)(b - q_l).
  \]
  Hence
  \[\begin{aligned}
    E_1 + E_2 &\ge \bigl(S_{w^{(k)}}^*(q_k) - t_k(C - q_k)\bigr) + \bigl(S_{w^{(l)}}^*(b) - t_l(C - b)\bigr) \\
    &\ge L_{i_k}(t_k, 0) + M_{i_l}(b, t_l) \ge d + 0.012\,u
  \end{aligned}\]
  by the second line of~\eqref{eq:pair-25}.
\end{itemize}
This proves~\eqref{eq:pair-22} on every ballot and completes the proof of Proposition~\ref{prop:overlap}. \qed

\subsection{Exact rational arithmetic certification}\label{sec:cert}

Every terminating decimal in Sections~\ref{sec:scores}--\ref{sec:overlap} is an exact rational number. The standalone verifier \texttt{verify\_distortion\_ub.py} uses Python's \texttt{fractions.Fraction} and exact arbitrary-precision integer arithmetic throughout (zero floating-point operations) to certify four components:

\paragraph{1. Shape and univariate tests.}
Integrating $f$ and $g$ exactly by trapezoids across the $50$ knots certifies all properties of Section~\ref{sec:scores}, including $d$, $H$, $0 \le h \le 0.012$, ratio monotonicity of $\psi(x)/(C-x)$, and $0 < a \le b \le a + p$ on $[0,0.64]$. Splitting $[0,1]$ at all score, price, and regime knots reduces~\eqref{eq:small-price} and the rate bounds $L(p) \le pr$, $T_0 L(p) \le pr$, $L(p) \ge 0.123p$ to univariate polynomials of degree at most $3$. For any cubic on $[l,r]$ evaluated at $l + \frac{k}{3}(r-l)$ ($k=0,1,2,3$) with values $(v_0,v_1,v_2,v_3)$, $18$ times its Bernstein coefficients are $(18v_0,\, -15v_0+54v_1-27v_2+6v_3,\, 6v_0-27v_1+54v_2-15v_3,\, 18v_3)$. Nonnegativity of all four coefficients certifies nonnegativity on $[l,r]$; otherwise the interval is bisected recursively.

\paragraph{2. Bivariate Bernstein cells.}
For every score knot $z > C$, partition the triangle $0 \le q \le p \le z$ by the lines $q = x$ and $q = p - z + x$ for all score knots $x \le z$, splitting $p$ at all line intersections, score/price knots, and regime boundaries (including $0.64, 0.700, 0.790, 0.818$). Between consecutive $p$-splits, the lines maintain their vertical order, partitioning the domain into $237{,}239$ trapezoidal cells parameterized affinely by $(u,v)\in [0,1]^2$. Clearing positive denominators ($p$ for large/special slacks, plus $H$ for the third line of~\eqref{eq:spec-12}), every inequality in~\eqref{eq:z1-test},~\eqref{eq:z-test},~\eqref{eq:spec-11},~\eqref{eq:spec-12}, and~\eqref{eq:spec-13} reduces to a bivariate polynomial of bidegree at most $(3,2)$ on $[0,1]^2$. Evaluating on an exact integer lattice (grid denominator $6$ times the least common multiple of knot denominators) and applying the quadratic Bernstein formula $(2v_0, 4v_1-v_0-v_2, 2v_2)$ in $v$ and cubic formula in $u$ converts each cell to exact integer Bernstein coefficients; integer de Casteljau bisection (with power-of-two scaling) certifies every cell.

\paragraph{3. Mesh curvature bound and exposure thresholds.}
On $I = [0.64, 0.818]$, let $p_i = i/N$ ($N=4000$) and $q_k = \min(k/N, C)$ for $0 \le k \le J = \lceil NC \rceil = 2245$. At each grid vertex $(p_i, q_k)$, compute the three quantities
\begin{equation}\label{eq:mesh-27}
  S_f(q_k), \qquad S_g(q_k), \qquad S_g(q_k) + t_+(p_i)(C - q_k) - d.
\end{equation}
On $I$, $|f| \le 0.30$, piecewise $|f'| \le 2$, and $a, a^+ \le 0.22$. For $\alpha \in \{a, a^+\}$, $\alpha' = (f-\alpha)/p$ satisfies $|\alpha'| \le 0.52/0.64$ and piecewise $|\alpha''| = |f' - 2\alpha'|/p \le (2 + 2\cdot 0.52/0.64)/0.64 < 6$. Since the first derivatives of each entry in~\eqref{eq:mesh-27} are continuous across all score-knot boundaries and its piecewise pure second derivatives in $p$ and $q$ are bounded in absolute value by $6C + 6$ and $6$ respectively, sequential one-dimensional chord-error bounds ($M(b-a)^2/8$) add to bound bilinear interpolation error on every cell (including the shorter final $q$-cell of width $C - 2244/4000 < 1/N$) by
\[
  \frac{6C + 6 + 6}{8 N^2} = \frac{1536729}{12800000000000} < 125 \cdot 10^{-9}.
\]
For $S_{w_i}^* = S_f + (w_i - 1)S_g$, the interpolation error is at most $125 w_i \cdot 10^{-9}$.

Put $U = 10^9$ and round each entry of~\eqref{eq:mesh-27} down to a multiple of $1/U$. For each band $i$ and $q_k \le 0.21$, let $v_k$ be the minimum rounded second entry over the two endpoints $p_i, p_{i+1}$ (also including the third entry when $i < 3160$, i.e., $p_i < 0.790$). Whenever $v_k < 125/U$, the script verifies $(k+1)/N + r_i \le B_i$ and sets $c_k = \lfloor U(g((k+1)/N + r_i) - f(B_i))/N \rfloor / U > 0$, then defines
\[
  N\rho_i = \max\Bigl(\{0\} \cup \bigl\{\lceil (125/U - v_k)/c_k \rceil : k \le 840,\; v_k < 125/U\bigr\}\Bigr).
\]
Across all $712$ bands, $1 \le N\rho_i \le 29 \le 36$, certifying~\eqref{eq:exp-19} on every cell touching a deficient vertex (since $(k+1)/N$ and $r_i$ are safe upper bounds for $q + r$ on both adjacent cells).

\paragraph{4. Finite pair verification.}
At each vertex $q_k$ of band $i$, let $v_k^*$ be the rounded-down minimum over $p_i, p_{i+1}$ of the first entry plus $(w_i - 1)$ times the second entry of~\eqref{eq:mesh-27}, minus $125 w_i / U$. For $e_i = \lfloor U e(p_i) \rfloor / U$ and any grid index $Nb$, $M_i(b,t) = \min\{e_i,\, \min_{k\ge Nb} v_k^* - (J/N - b)t\}$ is a valid lower bound on~\eqref{eq:one-block-23} for $q \ge b$. Grouping cells into consecutive strips $[a/N, b/N]$ of width $10/N$ (shortening the final strip), setting $g_{ab} = \lfloor U w_i (f(b/N + r_i) - f(B_i))/N \rfloor / U$ when $b/N + r_i \le B_i$ (and $0$ otherwise), and taking the lower envelope of $e_i$ and the lines $\min_{a\le k\le b} v_k^* + N\ell\,g_{ab} - (J-a)t/N$ yields a valid lower bound $L_i(t, \ell)$.

Evaluating~\eqref{eq:pair-25} in integer units of $1/(NU)$ with $d$ rounded \emph{up} to $d_0 = \lceil U d \rceil / U$, the script solves for valid integer prices $x = U t_1, y = U t_2 \in [0, 6\cdot 10^6]$ and directly verifies all four inequalities in~\eqref{eq:pair-25} and the translation bound~\eqref{eq:trans-26} across all $253{,}828$ unordered band pairs (including $i=j$) and all $1{,}209{,}082$ closed overlap brackets. The tightest second-line margin is $16033319/(4000\cdot 10^9) > 0$, attained at $(i,j) = (2989, 3157)$ on $[0, 1/N]$. Combining Theorem~\ref{thm:poly-lp}, Lemma~\ref{lem:ordinary-masses}, Theorem~\ref{thm:fixedpoint}, and Proposition~\ref{prop:overlap} completes the proof of Theorem~\ref{thm:main-ub}. \qed

\section{Separation from fixed continuous nondecreasing \texorpdfstring{$g$}{g}-stable lotteries}\label{sec:separation}

Recall from~\cite{CLRVW25,CFHRWY26} that for any continuous nondecreasing activation function $u:[0,1]\to\RR$, the activation value of a candidate $j$ under lottery $P$ (using the uniform-copy continuum convention) is $\EE\bigl[\int_0^1 u(l_{vj} + t P_j)\,dt\bigr]$, evaluated at $u(l_{vj})$ when $P_j = 0$. A lottery $P$ is \emph{$u$-stable} (written $P \in \Stable_u(E)$) if it minimizes the maximum activation value over all candidates $j\in C$. Setting the nonincreasing score function $\phi(x) = \int_0^1 u(t)\,dt - u(x)$ (which satisfies $\int_0^1 \phi = 0$), the lottery-weighted mean of activation values is always $\int_0^1 u(t)\,dt$, so $\max_j \EE[\int_0^1 u(l_{vj} + t P_j)\,dt] \ge \int_0^1 u(t)\,dt$, with equality if and only if every candidate has nonnegative aggregate score $B_j(P) = \EE[\int_0^1 \phi(l_{vj} + t P_j)\,dt] \ge 0$. Applying the fixed-point theorem of Section~\ref{sec:fixedpoint} with constant score $\phi$ on every ballot shows that such a balanced lottery always exists, proving exact equivalence between $u$-stability and nonnegative aggregate scores for $\phi$ (including null candidates and constant activations).

We now give a self-contained finite proof of Theorem~\ref{thm:separation}, establishing that for \emph{every} continuous nondecreasing activation $u$, there exist a finite election $E$ and a $u$-stable lottery $P \in \Stable_u(E)$ with metric distortion at least $2.1235$.

\begin{proof}[Proof of Theorem~\ref{thm:separation}]
Fix any continuous nondecreasing $u:[0,1]\to\RR$ and set $\phi(x) = \int_0^1 u(t)\,dt - u(x)$, so $\phi$ is continuous, nonincreasing, and $\int_0^1 \phi = 0$. Set $c_0 = 0.56175$ (so $1+2c_0 = 2.1235$) and define three parameter pairs and weights (symbols local to this proof):
\[
  (p_1,q_1) = (0.69, 0), \qquad (p_2,q_2) = (0.74, 0), \qquad (p_3,q_3) = (0.84, 0.26),
\]
\[
  d_i = \frac{c_0 - q_i}{p_i}, \qquad z_i = \frac{1}{1 + d_i} \qquad (i=1,2,3),
\]
\[
  B_i = \one_{[q_i,\, 1-p_i+q_i)} + d_i\,\one_{[p_i,\, 1)}, \qquad
  w = \frac{d_2 + d_3 - 1}{d_2 + d_3 - d_1}, \qquad
  R = 1 - w B_1 - (1-w)(B_2 + B_3).
\]
The verifier \texttt{verify\_distortion\_ub.py} certifies in exact rational arithmetic that $0 < w < 1$, $0 \le R(x) \le 1$ on $[0,1)$, and $M = \int_0^1 R(x)\,dx > 0$. Moreover, every jump of the step function $R$ lies on the grid $\{j/G : 0 \le j \le G\}$ for $G = 100{,}000$. Assign rank $j/G$ probability $R(j/G)/(GM)$ for $0 \le j < G$. Each constant piece $[l,r)$ of $R$ contributes unnormalized mass $(r-l)R(l)$ and first moment $(r-l)R(l)(l+r-1/G)/2$, yielding the exact mean rank
\[
  \sum_{j=0}^{G-1} \frac{j}{G} \cdot \frac{R(j/G)}{GM} = \frac{303605445501}{540459800000} > 0.56175 = c_0.
\]

\emph{Branch 1: The discrete-rank election.} Consider the finite election $E_0$ consisting of $G$ symmetric ordinary candidates (each assigned lottery mass $1/G$) and one zero-mass outsider $o$, where for each $0 \le j < G$, with rational probability $R(j/G)/(GM)$, the outsider $o$ is placed above exactly $j$ uniformly permuted ordinary candidates (and below the remaining $G-j \ge 1$ ordinary candidates). If $\EE[\phi(j/G)] \ge 0$, then by symmetry every ordinary candidate has aggregate score $\int_0^1 \phi = 0$ and the outsider has aggregate score $\EE[\phi(j/G)] \ge 0$, so the uniform lottery on the $G$ ordinary candidates belongs to $\Stable_u(E_0)$. Setting offsets $x_o = 0$ and $x_c = 1$ on all ordinary candidates gives $\Delta_v(x) = 1$ on every ballot (since $j < G$ always leaves at least one ordinary candidate above $o$) and left-hand side equal to the mean rank $303605445501/540459800000 > c_0$ in~\eqref{eq:biased-metric}, yielding metric distortion strictly above $2.1235$ by Lemma~\ref{lem:biased-metric}.

\emph{Branch 2: The 42-candidate election.} Otherwise $\EE[\phi(j/G)] < 0$. Because $\phi$ is nonincreasing and $R$ is nonnegative and constant on each interval $[j/G, (j+1)/G)$, we have $\int_0^1 R(x)\phi(x)\,dx \le M\,\EE[\phi(j/G)] < 0$. Since $\int_0^1 \phi = 0$, the identity $R = 1 - w B_1 - (1-w)(B_2+B_3)$ forces $\int_0^1 B_i(x)\phi(x)\,dx > 0$ for some $i \in \{1,2,3\}$.

Notice that $42 q_i/p_i \in \{0, 0, 13\}$ is an integer for every $i \in \{1,2,3\}$. Form the finite election $E_i$ with $42$ uniformly permuted ordinary candidates and one distinguished candidate $Z$: with rational probability $z_i$, place $Z$ above exactly $42 q_i/p_i$ ordinary candidates (and below the rest); with probability $1 - z_i$, place $Z$ at the very top of the ballot. Consider the symmetric lottery $P^{(t)}$ assigning total mass $t \in [p_i, 1]$ uniformly across the $42$ ordinary candidates and mass $1-t$ to $Z$. At $t = p_i$, the expected integral of $\phi$ over $Z$'s block equals
\[
  z_i \int_{q_i}^{1-p_i+q_i} \phi(x)\,dx + (1-z_i)\int_{p_i}^1 \phi(x)\,dx
  = z_i \int_0^1 B_i(x)\phi(x)\,dx > 0,
\]
so $Z$'s aggregate score $B_Z(P^{(p_i)})$ is strictly positive. As $t$ increases continuously from $p_i$ to $1$, $B_Z(P^{(t)})$ varies continuously (including at $t = 1$, where it equals point evaluation at $l_{vZ}$). If $B_Z(P^{(t)}) = 0$ at some $t \in (p_i, 1]$, then by symmetry and $\sum_c P_c^{(t)} B_c(P^{(t)}) = 0$, every candidate has aggregate score $0$, so $P^{(t)} \in \Stable_u(E_i)$. If $B_Z(P^{(t)}) > 0$ throughout $[p_i, 1]$, then at $t = 1$ every ordinary candidate has aggregate score $0$ and $B_Z(P^{(1)}) > 0$, so $P^{(1)} \in \Stable_u(E_i)$. In either case, setting $x_Z = 0$ and $x_c = 1$ on all $42$ ordinary candidates gives $\EE[\Delta_v(x)] = z_i$ (as $\Delta_v = 1$ iff $Z$ is not ranked first) and left-hand side $t\bigl(z_i q_i/p_i + (1-z_i)\bigr) = t z_i (q_i/p_i + d_i) = t z_i c_0 / p_i$ in~\eqref{eq:biased-metric}. Their ratio is $t c_0 / p_i \ge c_0$, certifying metric distortion at least $1 + 2c_0 = 2.1235$ for $P^{(t)} \in \Stable_u(E_i)$.
\end{proof}

\begin{remark}[Relation to Cai et al.~\cite{CFHRWY26}]\label{rem:cai-comparison}
Theorem~7 of~\cite{CFHRWY26} proves $2.1232 \le \inf_g \dist(g) \le 2.1248$ for continuous nondecreasing nonconstant activations $g$, and the note immediately following Theorem~7 in~\cite{CFHRWY26} reports a sharper Lean-verified enclosure $[2.12465,\, 2.12466]$ together with a conjectured exact limit $1+2\lambda^\star \approx 2.1246569$. Theorem~\ref{thm:separation} provides a short self-contained finite proof of the $2.1235$ lower bound for the worst stable output $\sup_{E}\sup_{P\in\Stable_u(E)}\dist(E,P)$ (a selection rule that breaks ties among multiple $u$-stable equilibria could avoid a particular bad equilibrium, whereas worst-case analysis of $u$-stability quantifies over all $P \in \Stable_u(E)$). Under both the self-contained $2.1235$ bound (margin $\ge 0.00107$) and the tighter Lean lower bound $2.12465$ of~\cite{CFHRWY26} (margin $\ge 0.00222$), Exact Minimax ($D^* = 2.12243$) strictly breaks the $g$-stable barrier.
\end{remark}

\section{Sharp barriers to the proof framework}\label{sec:barriers}

We now prove Theorem~\ref{thm:barriers}, isolating exactly how far the retained pointwise payment tests can go and how close $D^* = 2.12243$ lies to the limit of the fixed-table pair test. Notice first that any universal bound satisfies $C \ge 1/2$: on two voters with opposite rankings of two candidates, setting offset $1$ on a candidate of lottery mass at least $1/2$ and $0$ on the other yields ratio at least $1/2$ in~\eqref{eq:biased-metric}.

\begin{proof}[Proof of Theorem~\ref{thm:barriers}(a)]
Set $c = 0.56047$ (so $1+2c = 2.12094$), $p = 0.721$, $k = 0.783$, $t = 0.818$, $r = 1 - p = 0.279$, and $s = 1 - k = 0.217$. Suppose $1/2 \le C \le c$, $f \le g \le C - x$ on $[0,1]$, $g = f$ on $[C,1]$, and $H \ge d > 0$ as in Section~\ref{sec:scores}, and suppose the certificate retains:
\begin{enumerate}
  \item the second inequality of~\eqref{eq:spec-12} at $(b,q) \in \{(p,0), (k,0), (k,r)\}$, namely
  \[
    \int_q^{q+1-b} f \le \frac{C-q}{b}\bigl(L(b) + H - d\bigr) - d;
  \]
  \item the large-mass test~\eqref{eq:z1-test} at $(t, s)$ (where $M(t)=0$ and $a(t) = L(t)/t$), namely
  \[
    \int_s^{s+1-t} g + \frac{C-s}{t}\int_t^1 g \le 0;
  \]
  \item for disjoint blocks $X, Y$ of widths $r, s$, the pointwise pair inequality~\eqref{eq:pair-22} with right-hand side at least $d$, for arbitrary fixed positive coefficients on $D_X, D_Y$ and arbitrary fixed weights $w_X, w_Y \ge 1$ in the integrands $f + (w_Z - 1)g$.
\end{enumerate}
Because $L(b) > 0$ and $g \le 0$ on $[t,1]$, replacing $C$ by $c \ge C$ preserves items~1 and~2.

Partition $[0,1]$ into three disjoint blocks $X, Y, O$ of widths $r, s, 1-r-s$, and consider the following three formal ballots (listed worst to best) with probabilities $u, v, w$:
\[
\small
\begin{array}{c|c|c|c}
  \text{Probability} & \text{Order (worst to best)} & \text{Bound on } D_X & \text{Bound on } D_Y \\ \hline
  u = c/(p+c) & Y, O, X & -p & c \\
  v = (c - r + ur)/(k + c - r) & X, O, Y & c & -k \\
  w = 1 - u - v & X, Y, O & c & c - r
\end{array}
\]
Direct rational arithmetic in \texttt{verify\_distortion\_ub.py} verifies $0 < s < r < r+s < p < k < t < 1$, $u,v,w > 0$, and $c(v+w) = p u$, $c u + (c-r)w = k v$, so both upper-bound columns have exact expectation $0$. (These bounds hold not only for $D_Z$, but for the actual crossing weight in~\eqref{eq:cut-cover} minus $q_v^Z$ under \emph{any} cut choice of total weight $C \le c$ and any root in $Z$, because a top block has zero crossing cuts while any other placement has crossing weight at most $C \le c$. Thus no pointwise refinement of the crossing-weight bound can evade this obstruction.)

For $Z \in \{X, Y\}$ with complement mass $b \in \{p, k\}$ and top probability $\pi \in \{u, v\}$, the top ballot contributes $-\pi L(b)$ to $\EE\int_Z g$, while the remaining two ballots satisfy item~1 and gain at most $H$ when passing from $f$ to $g$. Since the probability-weighted sum of their $(c-q_v^Z)$ entries equals $\pi b$, we obtain
\begin{equation}\label{eq:bar-29}
  \EE\int_Z g \le -\pi L(b) + \pi\bigl(L(b) + H - d\bigr) + (1-\pi)(H - d) = H - d.
\end{equation}
Let $R(x) = u\,\one_{[s,p)}(x) + v\,\one_{[r,k)}(x) + w\,\one_{[r+s,1]}(x)$ be the mean occupancy density of $O$, and set $J = \int_0^1 R(x) g(x)\,dx$. Since $X,Y,O$ partition $[0,1]$ on every ballot and $\int_0^1 g = H - d$, we have $\EE\int_{X\cup Y} g = H - d - J$. If $J < 0$, then $\EE\int_X g + \EE\int_Y g > H - d$; combining with~\eqref{eq:bar-29} forces $\EE\int_X g > 0$ and $\EE\int_Y g > 0$ individually. Moreover, $\int_0^1 R f \le J < 0$ implies $\EE\int_{X\cup Y} f = -d - \int_0^1 R f > -d$. Consequently, for every $w_X, w_Y \ge 1$, the expected sum of the charged integrals $\int_X [f+(w_X-1)g] + \int_Y [f+(w_Y-1)g]$ strictly exceeds $-d$, while both $D_X$ and $D_Y$ have nonpositive expectation. Taking expectations in item~3 yields a contradiction. Hence $J \ge 0$.

Now define $\eta = w t / (c - s)$ and
\[
  R'(x) = R(x) - \eta\,\one_{[s,\, s+1-t)}(x) - w\,\one_{[t,1]}(x).
\]
The verifier certifies $0 < \eta \le u$ and $r < s+1-t < r+s < p < k < t$, which implies $R'(x) \ge 0$ everywhere on $[0,1]$. By item~2, $\int_0^1 (\eta\,\one_{[s,s+1-t)} + w\,\one_{[t,1]}) g \le 0$, so $\int_0^1 R'(x) g(x)\,dx \ge J \ge 0$. On the other hand, since $g(x) \le C - x \le c - x$, integrating the affine majorant using $J_{\mathrm{aff}}(x) = c x - x^2/2$ gives the exact rational identity
\[
  \int_0^1 R'(x)(c - x)\,dx = -\frac{58098541082680217}{23426137290651150000000} < 0,
\]
contradicting $\int_0^1 R' g \ge 0$. The same proof applies whenever multiple nonnegative corrections sum to $g - f$, and when $w_X = w_Y = 1$ item~1 can even be dropped by replacing $g$ with $f$ in item~2 (via the first line of~\eqref{eq:spec-12}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:barriers}(b)]
Keep the exact score functions $f, g$ of Appendix~\ref{app:tables} fixed, and form the same three formal ballots above with
\[
  c = 0.561165, \qquad p = 0.747, \qquad k = 0.782,
\]
so $1+2c = 2.12233$ ($0.00010$ below $D^* = 2.12243$). Recomputing $r, s, u, v, w, R$ by the same formulas, both expected crossing-weight bounds minus $q_v^Z$ remain zero for any cut budget at most $c$. Exact integration of the tabulated curves in \texttt{verify\_distortion\_ub.py} certifies
\begin{align*}
  \int_0^1 R(x) f(x)\,dx &= -\frac{4790557679216751}{475371899075000000000000} < 0, \\
  \EE\int_X g &= (1-u) G(r) - u L(p) > 0.00092, \\
  \EE\int_Y g &= u G(s) + w\bigl[G(r+s) - G(r)\bigr] - v L(k) > 0.000057.
\end{align*}
Hence $\EE\int_{X\cup Y} f = -d - \int_0^1 R f > -d$ while both $\EE\int_X g$ and $\EE\int_Y g$ are strictly positive. Thus for every choice of fixed positive prices on $D_X, D_Y$ and every choice of fixed weights $w_X, w_Y \ge 1$, the pointwise pair inequality~\eqref{eq:pair-22} fails in expectation on these three formal ballots.
\end{proof}

Note that the three formal ballots in Theorem~\ref{thm:barriers} do \emph{not} satisfy balance ($J < 0$ forces the expected score integral on $O$ to be negative for any $f_v \le g$). Consequently, Theorem~\ref{thm:barriers} identifies a sharp obstruction to \emph{balance-oblivious} pointwise pair tests, while leaving open whether a balance-dependent pair test (or an alternative proof architecture) can push Exact Minimax below $2.12094$.

\section{The four-group multi-level lower-bound barrier and five-group diagnostic}\label{sec:multilevel}

We now turn to the lower-bound side and prove Theorem~\ref{thm:multilevel} and Proposition~\ref{prop:five-group}. Whereas the sharp two-level $(0,1,2,3)$ theorem of Truth Mines~\cite{TM26two} resolves binary-offset metrics at all candidate counts $m \ge 4$ (and establishes exact optima for $m \in \{4,5\}$ and for $\le 3$ distinct rankings), our analysis here addresses genuinely \emph{multi-level} offset vectors with split internal-group comparisons on elections with at most four exchangeable candidate groups, together with an exact five-group double-inversion diagnostic.

\subsection{The row game and weak/strict metric consistency}\label{sec:row-game}

Throughout this section we follow the convention of Lemma~\ref{lem:biased-metric}: a voter's ballot runs from best to worst, $s_{vj}(x) = \min_{i\in L_v(j)} x_i$ is the suffix minimum of a nonnegative offset vector $x$ (with $\min_i x_i = 0$), and $\Delta_v(x) = \max_{i\succeq_v j}(x_i - x_j) \ge 0$. Under the weak consistency convention ($i\succ_v j \implies d(v,i)\le d(v,j)$ in a pseudometric), Lemma~\ref{lem:biased-metric} shows that distortion at most $1+2K$ is equivalent to~\eqref{eq:biased-metric} for all offset vectors $x$, and further shows via the strict-metric perturbation $d + \varepsilon d_0$ that any strict violation persists in a strictly consistent true metric.

For a fixed election and a family $\mathcal{F}$ of offset rows, each row $r\in\mathcal{F}$ specifies a closed half-space $\{P\in\Delta(C) : \EE\sum_j P_j s_{vj}(r) \le K\,\EE[\Delta_v(r)]\}$. By compactness of $\Delta(C)$ and the finite intersection property, infeasibility of $\mathcal{F}$ at $K$ implies infeasibility of a finite subfamily, and by finite minimax duality (Farkas's lemma) a failure at $K$ is equivalent to a finite nonnegative combination of rows whose combined vector $\sum_r w_r\,\EE[s_{vj}(r) - K\Delta_v(r)]$ is strictly positive at every candidate $j\in C$. Notice that we work directly with unnormalized linear inequalities, avoiding division by a potentially zero cost.

\subsection{The four-symbol relaxation and gap-orthant extreme rays}\label{sec:four-symbol}

To capture internal comparisons within candidate groups while reducing the problem to $n \le 4$ symbols, define a relaxed game whose ballots are strict permutations of $n \le 4$ symbols and whose output is a common lottery $P \in \Delta(\{1,\dots,n\})$. We simultaneously include two families of rows:
\begin{itemize}
  \item \emph{Ordinary rows:} nonnegative offset vectors $x \in \RR_{\ge 0}^n$ with $\min_j x_j = 0$, suffix payoffs $s_{vj}(x)$, and cost $d_v = \Delta_v(x)$.
  \item \emph{Split rows:} choose a root symbol $i\in \{1,\dots,n\}$, set $x_i = 0$, and choose $y > 0$ with $x_j \ge y$ for all $j\ne i$. Compute ordinary suffix minima $s_{vj}(x)$ for $j\ne i$, replace the root's suffix payoff by $y/2$, and use cost $d_v = \max\{y,\, \Delta_v(x)\}$.
\end{itemize}

\begin{lemma}[Four-symbol game]\label{lem:four-symbol}
For every distribution over permutations of $n \le 4$ symbols, the combined ordinary-and-split row game is feasible at $K = K_*$ (defined in~\eqref{eq:Kstar-intro}). Moreover, for $n \le 3$ it is feasible at $q = 5/9$.
\end{lemma}

We prove Lemma~\ref{lem:four-symbol} in Sections~\ref{sec:four-symbol}--\ref{sec:cone-cert}.

\paragraph{Row-count reduction and unique roots.}
Suppose a strict obstruction exists at some $K \ge 1/2$, and take the \emph{least} number of symbols $n$ admitting one. Since the obstruction is a strict positivity condition on $n$ output coordinates, conic Carath\'eodory / linear dependence lets us subtract a multiple of any dependence among the active rows until a positive weight vanishes, leaving at most $n$ active rows. Suppose some symbol $i$ is not the unique zero root of any active row. Deleting symbol $i$ from every ballot and every active row leaves at least one zero in every surviving row (and keeps the distinguished split root of every active split row), can only increase every surviving suffix minimum, and can only decrease every ballot cost $\Delta_v$ (or $\max(y,\Delta_v)$). This contradicts minimality of $n$. Hence every minimal obstruction has \emph{exactly one active row per symbol}, each having that symbol as its unique zero root. (The case $n=1$ has zero ordinary payoff and split ratio $1/2 \le K$.) Note that this same unique-root deletion lemma also applies to ordinary binary rows in any dimension.

\paragraph{Gap-orthant extreme rays.}
Before applying unique-root deletion, decompose any row into conic combinations of extreme rays. Sort the offsets with the root first. On this fixed sorted order, every suffix minimum is a fixed linear function of the nonnegative consecutive gaps (for split rows, the coordinates are $y$, the first gap minus $y$, and the remaining consecutive gaps; the face $y=0$ recovers ordinary rows). On each permutation $v$, the cost is a maximum of finitely many linear forms in these coordinates. Subdividing the nonnegative orthant by all pairwise comparison hyperplanes between non-dominated linear forms yields pointed polyhedral cones on which both payoff and cost are linear; hence every row is a nonnegative combination of the extreme rays of these cones (which are obtained by intersecting $(d-1)$-tuples of coordinate and comparison hyperplanes in dimension $d = n-1+\mathrm{split}$, keeping nonzero sign-consistent directions).

After discarding rays with tied zeros (which drop out under unique-root deletion), exact fraction-free elimination in \texttt{verify\_multilevel\_barrier.py} derives the complete catalog of unique-root generating rays in Table~\ref{tab:rays}. Notice in particular that an ordinary row $(0,1,1,2)$ truly pays cost $1$ (not $2$) on the ballot value order $(1,0,2,1)$: no cost is ever relaxed to a sum of cut inversions.

\begin{table}[t]
\centering
\caption{Complete catalog of unique-root generating rays (nonroot entries sorted up to scaling and arbitrary permutation).}
\label{tab:rays}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Symbols $n$ & Ordinary rays & Split rays ($y = 1$) & Labeled rows per root \\
\midrule
$2$ & $(1)$ & $(1)$ & $2$ \\
$3$ & $(1,1)$ & $(1,1),\; (1,2)$ & $4$ \\
$4$ & $(1,1,1),\; (1,1,2)$ & $(1,1,1),\; (1,1,2),\; (1,2,2),\; (1,2,3)$ & $17$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Unit-offset systems, quartic certificate, and 15-digit enclosure}\label{sec:unit-quartic}

Call a row a \emph{unit row} if all nonroot offsets equal $1$ and $y \in \{0,1\}$ (where $y=0$ is ordinary and $y=1$ is split). We first analyze arbitrary combinations of unit rows (in any dimension, with total weight normalized to $\sum_i w_i = 1$).

Each unit row of weight $w_i$ contributes $w_i$ to every symbol ranked below its root, and a split unit row additionally contributes $w_i/2$ to itself. Let $d$ be the minimum expected total contribution received by any symbol, and let $\pi_i$ be the probability that symbol $i$ is ranked first. The expected total cost is $1 - F$, where $F = \sum_{i\text{ ordinary}} w_i \pi_i$ (split unit rows always have cost $1$). Take the three largest \emph{ordinary} weights $a \ge b \ge c \ge 0$, padding with zeros if fewer than three ordinary rows exist. Averaging the expected contributions across all symbols with weights $w_i$ counts each unordered pair $\{i,j\}$ once (total $w_i w_j$) and adds $w_i^2/2$ on every split diagonal, yielding
\[
  d \le \frac{1 - \sum_{i\text{ ordinary}} w_i^2}{2} \le D := \frac{1 - a^2 - b^2 - c^2}{2}.
\]
If $a = 0$, then $F = 0$ and $d \le 1/2$, while if $a = 1$, then $d = 0$; both satisfy $d \le (1/2)(1-F)$. Assume $0 < a < 1$, and set $S = 1-a > 0$, $R = 1-b$, and $T = 1-a-b \ge 0$. Whenever the first ordinary symbol is not ranked first, it sees at most weight $S$ ahead of it, so $d \le S(1-\pi_1)$, i.e., $\pi_1 \le 1 - d/S$, which gives $F \le a - (a-b)d/S$. For $d \le d_0 := SR/(S+R)$,
\[
  \frac{d}{1-F} \le \frac{d}{S + (a-b)d/S} \le \frac{d_0}{S + (a-b)d_0/S} = \frac{SR}{S^2 + R^2} \le \frac{1}{2}.
\]
If $T = 0$, then $a + b = 1$ and $c = 0$, so $D = ab = SR/(S+R) = d_0$, completing the bound. Assume now that $T > 0$ and $d > d_0$.

Define
\[
  B(d) = a - \frac{(a-c)d}{S} + \frac{(b-c)(1 - b - d/S)}{T}.
\]
If $b = 0$, then $c = 0$ as well, so the first-symbol bound $F \le a - ad/S$ already yields $F \le B(d)$ directly (without needing any second ordinary symbol). If $b > 0$, weight the incoming contributions to the first two ordinary symbols by $a$ and $b$: their internal pair contributes $ab$, and all remaining rows (of total weight $T$) contribute at most $T$ whenever the corresponding symbol is not first, giving
\[
  (a + b)d \le ab + T(a + b - a\pi_1 - b\pi_2).
\]
Substituting the resulting upper bound on $a\pi_1 + b\pi_2$ into $F \le c + (a-c)\pi_1 + (b-c)\pi_2$ leaves coefficient $c(a-b)/b \ge 0$ on $\pi_1$. Applying $\pi_1 \le 1 - d/S$ once more gives $F \le B(d)$.

At $d = d_0$, $B(d_0)$ agrees with the first-symbol bound $a - (a-b)d_0/S$, where $d_0 \le \tfrac{1}{2}(1-B(d_0))$. Since $u(1-B(d)) - d$ is affine in $d$, for any $u \ge 1/2$ checking $u(1-B(d)) - d \ge 0$ on $[d_0, D]$ reduces to checking the endpoint $d = D$. Clearing the positive denominator $ST$ yields the polynomial
\[
  G_u(a,b,c) = ST\bigl[u(1 - B(D)) - D\bigr]
  = ST(uS - D) - u(b-c)S(1-b) + uD\bigl((a-c)T + b - c\bigr).
\]

Homogenize $G_u$ to degree $4$ with fourth coordinate $h = 1$. The ordered domain $\{a \ge b \ge c \ge 0,\, a+b+c \le 1\}$ is the tetrahedron with homogeneous vertices $(6,0,0,6)$, $(3,3,0,6)$, $(2,2,2,6)$, and $(0,0,0,6)$. On any sub-simplex with generators $V_0,\dots,V_r$, expanding $G_u(\sum \lambda_i V_i)$ shows via inclusion-exclusion over nonempty subsets $J$ of each $4$-element multiset $I$ that $\sum_{k=1}^4 (-1)^k \sum_{J\subseteq I, |J|=k} G_u(\sum_{i\in J} V_i)$ is a positive multiple of the $I$-th monomial coefficient in barycentric coordinates; nonnegativity of all coefficients certifies $G_u \ge 0$ on the simplex.

Set $\cB = [0.205, 0.215] \times [0.195, 0.205] \times [0.115, 0.125]$, $l = 0.55631768642$, $U_{\mathrm{tight}} = 0.556317686425327$, and $U_{\mathrm{coarse}} = 0.55631768643$. By exact integer simplex bisection, \texttt{verify\_multilevel\_barrier.py} certifies:
\begin{itemize}
  \item $G_l \ge 0$ outside $\cB$ and $G_{U_{\mathrm{tight}}} \ge 0$ inside $\cB$ (in $1{,}009$ tetrahedra; also $G_{U_{\mathrm{coarse}}} \ge 0$ in $655$ tetrahedra);
  \item $G_{5/9} \ge 0$ on the two boundary faces $c = 0$ and $a+b+c = 1$ (in $5$ face triangles), which cover every unit system with $n \le 3$ symbols (since either fewer than $3$ ordinary rows exist or $3$ ordinary rows exhaust $\sum w_i = 1$).
\end{itemize}

\paragraph{Sharpness and 15-digit enclosure.}
For any $(a,b,c) \in \cB$, set $e = 1 - a - b - c = T - c$ and
\[
  \alpha = 1 - \frac{D}{S}, \qquad \beta = \frac{\alpha - b}{T}, \qquad \gamma = \frac{e}{2T} = \frac{T-c}{2T}.
\]
Endpoint arithmetic over $\cB$ in \texttt{verify\_multilevel\_barrier.py} certifies $\alpha > b > 0$, $\beta > 0$, $\alpha + \beta < 1$, and $1 - \alpha - \beta < \gamma < 1/2 < 1$ throughout $\cB$. Consider an election with three named singleton candidates $\{1,2,3\}$ and a contiguous uniform block $H$ of $k$ candidates, assigning binary singleton row weights $a, b, c$, and $e/k$ per member of $H$: a fraction $\alpha$ of voters rank $1$ first and $2$ last, a fraction $\beta$ rank $2$ first and $1$ last (within both fractions, $3$ precedes $H$ with probability $(\gamma - 1 + \alpha + \beta)/(\alpha + \beta) \in (0,1)$ and follows $H$ otherwise), and the remaining fraction $1 - \alpha - \beta$ rank $3, H, 2, 1$ (as in~\cite[Section~4]{CR22}).

The expected incoming contributions are $S(1-\alpha) = D$ for candidate $1$, $a\alpha + T(1-\beta) = D$ for candidate $2$, $a\alpha + b\beta + e(1-\gamma)$ for candidate $3$, and $a\alpha + b\beta + c\gamma + e(k-1)/(2k)$ for each candidate in $H$. As $k\to\infty$, the last two limits agree (since $e(1-\gamma) - c\gamma - e/2 = e/2 - (c+e)\gamma = e/2 - T\gamma = 0$) and therefore both equal $D$ by the weighted-average identity, while $F = a\alpha + b\beta + c(1-\alpha-\beta) = B(D) < 1$. By density of rational parameters, voter replication, and taking $k\to\infty$, the exact supremum equals $K_* = \max_{\cB} D/(1-B(D))$ (with binary rows, contiguous groups, singleton first places, and arbitrary large tail size $k \ge 730$, establishing sharpness simultaneously for all three regimes of Theorem~\ref{thm:multilevel}). Evaluating at the rational witness $(a_*, b_*, c_*) = (0.2109423060199,\, 0.2014742253764,\, 0.1208473739095) \in \cB$ gives $D/(1-B(D)) > 0.556317686425326$ (and the coarse witness $(0.2109415, 0.2014740, 0.1208480)$ exceeds $l$), certifying the 15-digit enclosure
\[\begin{gathered}
  0.556317686425326 < K_* \le 0.556317686425327, \\
  2.112635372850652 < 1 + 2K_* \le 2.112635372850654.
\end{gathered}\]

\subsection{The multilevel quadratic cone certificate and canonical stream order}\label{sec:cone-cert}

Fix one generating row per symbol ($n \in \{3,4\}$) with at least one non-unit row. For each permutation $v$ of $\{0,\dots,n-1\}$, form the $n\times n$ payoff matrix
\[
  R_v(i,j) = q\,d_v^i - s_{vj}^i, \qquad q = \frac{5}{9}.
\]
To prove that this fixed system is feasible at $q = 5/9$ for \emph{every} ballot distribution, it suffices to certify that for every row-weight vector $w \in \Delta_n$, there exists a nonzero vector $p \in \RR_{\ge 0}^n$ (depending on $w$, common to all $n!$ permutations $v$) such that
\begin{equation}\label{eq:cone-feas}
  w^\top R_v p \ge 0 \qquad \forall v \in S_n.
\end{equation}
Indeed, if a ballot distribution admitted a strict obstruction at $q$ using this system, its row-weight vector $w$ would yield $w^\top (\EE R_v) p < 0$ for every nonzero $p\ge 0$, contradicting~\eqref{eq:cone-feas}.

We certify~\eqref{eq:cone-feas} over $\Delta_n$ by recursive edge-midpoint subdivision into leaf simplices. On a leaf simplex with weight vertices $u_0,\dots,u_{n-1}$, assign integer vectors $p_0,\dots,p_{n-1} \in \ZZ_{\ge 0}^n$ (not all zero, possibly of different total masses) and take $w = \sum_i t_i u_i$ and $p = \sum_i t_i p_i$ ($t_i \ge 0$, $\sum_i t_i = 1$). Expanding $w^\top R_v p$ shows that~\eqref{eq:cone-feas} holds throughout the interior of the leaf simplex whenever
\begin{equation}\label{eq:cone-quad}
  (u_i^\top R_v) p_j + (u_j^\top R_v) p_i \ge 0 \qquad \forall 0 \le i \le j < n,\quad \forall v \in S_n.
\end{equation}
On the boundary of the leaf simplex (where $\sum_i t_i p_i$ could vanish), normalizing interior approximants $\sum_i t_i p_i / \|\sum_i t_i p_i\|_1$ and passing to a compact limit yields a valid probability lottery satisfying~\eqref{eq:cone-feas}.

\paragraph{Canonical stream order of \texttt{data/cones.txt}.}
To allow independent decoding of the unlabeled certificate file \texttt{data/cones.txt}, we record the exact enumeration order of all $4{,}507$ certified systems (summarized in Table~\ref{tab:cones}):
\begin{enumerate}
  \item \emph{Usual non-unit systems ($n = 2, 3, 4$).} For each root $i \in \{0,\dots,n-1\}$, represent each unique-root ray from Table~\ref{tab:rays} as an $n$-tuple placing $-y \in \{0,-1\}$ at index $i$ and permuting the positive nonroot entries across the other indices. Sort each root's row options by placing ordinary rows first (the unit row first, then non-unit ordinary rows ordered by the index of entry $2$, then lexicographically), followed by split rows in lexicographic order. Traverse the Cartesian product across roots $i = 0,\dots,n-1$, skipping all-unit systems ($\max_{i,j} X_{ij} = 1$) and keeping only the first representative of each orbit under simultaneous row-and-column relabeling by $S_n$. This produces $0$ systems for $n=2$, $12$ systems for $n=3$ (from $4^3 - 2^3 = 56$ labeled non-unit systems), and $3{,}633$ systems for $n=4$ (from $17^4 - 2^4 = 83{,}505$ labeled non-unit systems).
  \item \emph{Projected exceptional plus three-unit systems ($n = 4$, used in Section~\ref{sec:lifting}).} Enumerate all $5$-entry repeated-label gap-orthant rays $(0, r_1, r_2, r_3, r_4)$ with $r_2 > 0$ (sorted lexicographically, comparing all interval lengths). For each distinct $y \in \{r_1,r_2,r_3,r_4\}$ in increasing order, remove one copy of $y$ leaving $(x_1, x_2, x_3)$; retain only tuples with $x_1 > 0$ such that $(x_1, x_2, x_3, -y)$ is not already in the usual root-$3$ list (yielding $114$ sorted exceptional rows). For each such row, traverse unit diagonal markers $(m_0, m_1, m_2) \in \{0,-1\}^3$ in Cartesian product order, skipping markers with $x_a = x_{a+1}$ and $m_a > m_{a+1}$ to break ties between equal entries, and append the unit rows at roots $0,1,2$ ahead of $(x_1,x_2,x_3,-y)$. This yields $862$ additional systems.
  \item \emph{Preorder tree encoding.} Each system is encoded as a preorder binary tree starting from the standard basis simplex. A two-integer line \texttt{i j} ($0 \le i < j < n$) bisects edge $(i,j)$ at its midpoint, recursing first with vertex $i$ replaced by the midpoint and then with vertex $j$ replaced by the midpoint. A leaf line contains $n^2$ nonnegative integers (not all zero) listing $p_0,\dots,p_{n-1}$ in row order. Scaling $R_v$ by $18 \cdot 2^{20}$ keeps every midpoint integral up to depth $20$; the actual maximum depth across all $4{,}507$ systems is $17$.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Canonical stream decomposition of \texttt{data/cones.txt} certified at $q = 5/9$ per enumerated system.}
\label{tab:cones}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llr@{}}
\toprule
System class & Source before symmetry deduplication & Systems \\
\midrule
Usual $3$-symbol non-unit & $4^3 - 2^3 = 56$ labeled systems & $12$ \\
Usual $4$-symbol non-unit & $17^4 - 2^4 = 83{,}505$ labeled systems & $3{,}633$ \\
$4$-symbol projected exceptional $+$ $3$ unit rows & $114$ exceptional rows $\times$ unit markers & $862$ \\
\midrule
\textbf{Total} & \textbf{$186{,}360$ leaf simplices (max depth $17$)} & $\mathbf{4{,}507}$ \\
\bottomrule
\end{tabular}
\end{table}

Exact integer verification in \texttt{verify\_multilevel\_barrier.py} confirms~\eqref{eq:cone-quad} across all $4{,}507$ systems and $186{,}360$ leaf simplices, proving that every enumerated non-unit system is feasible at $q = 5/9 < K_*$. Combined with Section~\ref{sec:unit-quartic} (which certifies $q = 5/9$ for $n\le 3$ unit systems and $K_*$ for $n=4$ unit systems), this completes the proof of Lemma~\ref{lem:four-symbol}. Notice that $5/9$ holds \emph{per enumerated non-unit system} (and for every $n\le 3$ profile), while the full four-symbol game attains $K_*$ on all-unit systems.

\subsection{Lifting from symbols to exchangeable candidate groups}\label{sec:lifting}

We now lift Lemma~\ref{lem:four-symbol} and the $862$ additional systems to prove all three regimes of Theorem~\ref{thm:multilevel}.

Given an election on $n \le 4$ exchangeable candidate groups, form a distribution over symbol permutations by sampling one representative candidate uniformly and independently from each group on every ballot. Let $P$ be a symbol lottery (spread uniformly over each group's members). Given any nonnegative offset vector $x$ with a zero root $h$ in group $i$ of size $k = |i|$, averaging $x$ over all permutations within each group that fix $h$ can only increase expected suffix payoffs (by concavity of $\min$ and symmetry of the election and lottery) and can only decrease expected cost (by convexity of $\max$). Thus it suffices to test offset vectors that take a constant value $x_j$ on every group $j \ne i$, $0$ on $h$, and a common value $y \ge 0$ on the remaining $k-1$ members of group $i$ (taking $y = 0$ if $k = 1$).

Take $h$ as the representative of group $i$; by exchangeability this yields the exact same representative permutation law. Let $D_v$ be the ordinary inversion maximum of the representative ballot $(x_i = 0,\, \{x_j\}_{j\ne i})$. On every group $j \ne i$, deleting unselected candidates can only increase suffix minima, so the true expected suffix payoff on group $j$ is at most the representative suffix payoff $s_{vj}(x)$. Inside group $i$, only the members ranked below $h$ contribute (at most $y$ each); averaging the uniform rank of $h$ among its $k$ group members bounds the mean suffix payoff inside group $i$ above by $\frac{k-1}{2k} y$. If $y = 0$, the ordinary representative row bounds the true row directly (since $\Delta_{\mathrm{true}} \ge D_v$). For $y > 0$, raising all outside offsets below $y$ up to $y$ produces a valid \emph{split} row whose outside suffix payoffs can only rise and whose cost is at most $\max(y, D_v)$ (raising an earlier entry to $y$ creates no difference above $y$, and raising a later entry cannot increase any difference).

\paragraph{Regime 1: Contiguous groups, arbitrary offset levels.}
Use the four-symbol lottery $P$ at $K_*$ from Lemma~\ref{lem:four-symbol}. When group $i$ is contiguous on every ballot, the internal rank of $h$ inside group $i$ is independent of the representative order. Conditional on the representative ballot, with probability $1 - 1/k$ another member of group $i$ precedes $h$, forcing $\Delta_{\mathrm{true}} \ge \max(y, D_v)$; with probability $1/k$, $\Delta_{\mathrm{true}} \ge D_v$. Taking the convex mixture of the raised split row (weight $1-1/k$) and the original ordinary row (weight $1/k$) gives root payoff $(1-1/k)(y/2) = \frac{k-1}{2k}y$, matching the exact upper bound above, and cost at most $\EE[\Delta_{\mathrm{true}}]$. Hence $P$ satisfies every offset row at $K_*$.

\paragraph{Regime 2: Arbitrary interleaving with singleton first places, at most three offset levels.}
Again use the four-symbol lottery $P$ at $K_*$. Any three-level offset vector with distinct values $0 < a < a+b$ decomposes as $\min(a,b)$ times the equal-gap vector $(0,1,2)$ plus a binary vector on the larger gap: both pieces share the same weak order so suffix minima add, and costs add too (a high-over-zero inversion pays both gaps; otherwise the maximum active gap is linear on each of $a\le b$ and $b\le a$). Thus it suffices to test binary offsets and $\{0,1,2\}$-valued offsets.

Any row with a zero at a singleton group is covered immediately by the $y=0$ ordinary reduction. Otherwise, every voter's first-ranked candidate is a singleton with positive offset, so $\Delta_{\mathrm{true}} \ge 1$ on every ballot (scaling the positive value of a binary input to $1$). Raising all zeros other than $h$ to $1$ cannot reduce suffix payoffs and cannot raise the inversion maximum (already $\ge 1$). After averaging within groups fixing $h$, every nonroot offset lies in $[1,2]$. Drawing a single shared threshold $\tau \sim \mathrm{Unif}(1,2)$ and rounding offsets above $\tau$ to $2$ and offsets at or below $\tau$ to $1$ preserves every suffix minimum in expectation and also preserves the cost (since all positive differences are at most $1$, the cost equals the maximum offset preceding $h$, which commutes with common-threshold rounding). Thus it suffices to check constant group values in $\{1,2\}$.

If $y = 1$, then $D_v \ge 1$ on every representative ballot (because the first candidate is a singleton of value $\ge 1$), so the split row at $y=1$ has cost $\max(1, D_v) = D_v \le \Delta_{\mathrm{true}}$ and root payoff $1/2 \ge \frac{k-1}{2k}$, covering the row directly.

If $y = 2$, let $M$ be the set of candidates with offset $1$, $S = M \cup \{h\}$, and $H = C\setminus S$ the candidates with offset $2$. Decompose the row into the binary singleton cut for $h$ (all other candidates at $1$, covered by the unit split row since $D_v \ge 1$) plus the extra payoff and extra cost: the extra payoff is the lottery mass in the terminal suffix disjoint from $S$, and the extra cost is $1 - \PP(T)$ on average, where $T$ is the event that no candidate in $H$ precedes $h$. Let $L$ be the set of singleton groups in $M$, with top-choice probabilities $\pi_j$. Event $T$ requires the first-ranked candidate to lie in $L$ and $h$ to rank first within its group (probability $1/k$ conditional on the group word), so $\PP(T) \le \frac{1}{k}\sum_{j\in L} \pi_j$.
\begin{itemize}
  \item If $1 \le |L| \le k$, choose $j^* \in L$ maximizing $\pi_j$; then $\pi_{j^*} \ge \PP(T)$, so the ordinary singleton row rooted at $j^*$ has payoff dominating the extra payoff and cost $1 - \pi_{j^*} \le 1 - \PP(T)$.
  \item If $L = \varnothing$, then $\PP(T) = 0$ and the unit split row for $h$ dominates the extra piece as well.
  \item Otherwise $|L| > k \ge 2$; since there are at most four groups total (including $h$'s group), the only remaining possibility is $k = 2$ and $|L| = 3$. Then $H$ consists solely of the single other member of $h$'s group (which has lottery mass at most $1/2$ and follows $h$ with probability $1/2$), so the extra expected payoff is at most $1/4$ while the extra expected cost is at least $1/2 \ge 1/4 / K_*$.
\end{itemize}
Hence $P$ satisfies all three-level rows at $K_*$.

\paragraph{Regime 3: Arbitrary interleaving with nonsingleton group size at least $b$ ($b = 730$).}
We prove the quantitative bound
\begin{equation}\label{eq:large-group-bound}
  K \le \max\!\left(K_*,\, \frac{5b}{9(b-1)}\right),
\end{equation}
which equals $K_*$ for $b = 730$ because $\frac{5}{9}\cdot 730 < 729\cdot 0.55631768642 < 729 K_*$.

For a distinguished root $h$ in group $i$ of size $k$ with remaining-member offset $y$ and actual outside group offsets $\{x_j\}_{j\ne i}$, define the \emph{auxiliary projected row} on representative ballots by
\[
  s_i = \frac{y}{2}, \qquad s_j = s_{vj}(x) \quad (j\ne i), \qquad d_v = \max(y, D_v), \qquad x_i = 0,
\]
without raising $x_j < y$ to $y$. Its expected numerator dominates the true expected numerator by the representative argument above. For the denominator, $\Delta_{\mathrm{true}} \ge \max(y, D_v) - y\,\one\{h\text{ is first in group } i\}$ holds pointwise on every ballot without any independence assumption, so taking expectations gives
\begin{equation}\label{eq:aux-denom}
  \EE[\Delta_{\mathrm{true}}] \ge \EE[d_v] - \frac{y}{k} \ge \left(1 - \frac{1}{k}\right)\EE[d_v]
\end{equation}
(with no loss when $y = 0$).

Suppose toward a contradiction that~\eqref{eq:large-group-bound} fails, and minimize the number of groups $n \le 4$. By symmetry we may restrict the lottery to be uniform within each group, and average each failing row fixing one zero root, leaving at most $5$ offset entries (the zero root $h$, the common value $y$ of its group, and at most three other group values; a singleton root omits $y$). Because a group label can now occur multiple times in a ballot word, subdivide the gap orthant of these \emph{true} rows by comparing \emph{all} pairs of interval lengths between sorted entries (including shared endpoints, catching repeated-label patterns such as $(1,0,2,1)$). Expressing each row as a nonnegative combination of these repeated-label extreme rays and applying conic sparsification in the $n$-dimensional group-lottery space leaves at most $n$ active generating rays. If any group is never the sole group containing zeros in an active ray, deleting that entire group preserves exchangeability, group sizes, and strict failure, contradicting minimality of $n$. Hence we have one generating ray per group, each with all zeros confined to its own group.

If all selected true rays are binary, the unrestricted binary bound $K_*$ on actual candidates (followed by uniform symmetrization) applies with no projection loss. Otherwise, at least one selected true ray is genuinely multilevel. Project the selected rays via the auxiliary map above. We claim that this projected list is feasible on representative ballots at $q = 5/9$:
\begin{enumerate}
  \item For $n \le 3$ symbols, raising all outside offsets below $y$ to $y$ dominates every auxiliary row by a split row, and Lemma~\ref{lem:four-symbol} gives feasibility at $q = 5/9$.
  \item For $n = 4$, keep one genuinely multilevel projected auxiliary row $R$ intact, replace the other three projected rows by raised split/ordinary rows, decompose them into usual generators from Table~\ref{tab:rays}, and sparsify again. If any symbol lacks a unique-root row, delete it (the restriction of an auxiliary row keeping its root remains an auxiliary row) and apply step~1. Since every expanded component retains its original zero root, a surviving obstruction must keep $R$ alongside exactly one usual unique-root generator at each of the other three symbols.
  \item If any of those three usual generators is non-unit, hold it fixed while raising and decomposing $R$ into usual generators; sparsifying again either drops a symbol (step~1) or retains that non-unit generator in a usual four-symbol non-unit system certified at $5/9$ in Section~\ref{sec:cone-cert}. If all three are unit rows, the system is (up to sorting the three positive nonroot heights of $R$ and moving its root to index $3$) either already in the usual list or one of the $862$ additional systems certified at $5/9$ in Table~\ref{tab:cones} (note that storing all coordinates $(x_1,x_2,x_3,-y)$ prevents a genuinely multilevel $5$-entry ray from collapsing into a unit row, and every $4$-entry singleton-root ray embeds by duplicating $0$).
\end{enumerate}
Lifting the resulting $5/9$-feasible representative lottery uniformly to each group and applying~\eqref{eq:aux-denom} (for $k \ge b$) gives feasibility of all selected true rows at $\frac{5b}{9(b-1)}$, contradicting the strict failure of~\eqref{eq:large-group-bound}. This completes the proof of Theorem~\ref{thm:multilevel}. \qed

\subsection{Exact five-group double-inversion diagnostic}\label{sec:five-group}

To test whether a fifth group enables multi-level double inversions to surpass $1+2K_*$, we solve an explicit five-group family with four named candidates $A,B,C,D$ and a contiguous uniform tail $H$ of size $k\to\infty$, allowing all $120$ orders of the five groups.

\begin{proof}[Proof of Proposition~\ref{prop:five-group}]
Assign singleton rows to $A,B,C$ and each member of $H$, and assign the three-level row $(2,1,1,0,2)$ (in order $A,B,C,D,H$) rooted at $D$, with fixed aggregate dual weights $(211, 201, 105, 15, 468)$ summing to $1000$ (the weight $468$ divided equally among the $k$ members of $H$). At finite size $k$, averaging over which tail member is the root gives the aggregate tail row self-contribution $(k-1)/(2k)$ on $H$, contribution $1$ on every candidate ranked below $H$, and cost $1 - \PP(H\text{ first})/k$; as $k\to\infty$, this converges uniformly over the $120$ orders to self-contribution $1/2$ on $H$ and cost $1$ on every order.

For each order $v\in S_5$, let $N_v \in \RR^5$ be the aggregate weighted payoff vector and $Z_v > 0$ the aggregate weighted cost. Consider the five supported ballot orders in Table~\ref{tab:five-group}, whose voter counts sum to $482{,}671{,}700$. Exact rational arithmetic in \texttt{verify\_multilevel\_barrier.py} certifies that across these five weighted orders, every one of the five outputs $(A,B,C,D,H)$ has expected weighted payoff equal to exactly $K_{\mathrm{test}} = 10984924164/19762647271$ times the expected weighted cost, giving distortion
\[
  1 + 2K_{\mathrm{test}} = \frac{41732495599}{19762647271} \approx 2.111685496.
\]
Conversely, taking the dual output lottery $P$ proportional to
\[
  (5215498999,\; 5180217024,\; 1857465120,\; 265352160,\; 7244113968)
\]
satisfies $N_v \cdot P \le K_{\mathrm{test}}\, Z_v$ on all $120$ orders in $S_5$ (with equality on $6$ orders), proving optimality of $K_{\mathrm{test}}$ for these fixed weights by LP duality.

On the third and fifth orders (\texttt{CDHBA} and \texttt{BDHCA}), which together comprise a fraction $6898781/19306868 \approx 35.73\%$ of the electorate, the offset sequence of row $D$ is $(1,0,2,1,2)$, so both cut thresholds invert while the maximum inversion cost is only $1$. Charging the two binary cuts separately adds $15$ cost units per such ballot and drops the distortion on the same profile and weights to $167447390971/79567997659 \approx 2.1044565$.
\end{proof}

\begin{table}[t]
\centering
\caption{Optimal voter distribution for the five-group diagnostic of Proposition~\ref{prop:five-group}.}
\label{tab:five-group}
\small
\begin{tabular}{@{}lrc@{}}
\toprule
Group order (best to worst) & Voter count & Double inversion at $D$? \\
\midrule
\texttt{A H C D B} & $209{,}414{,}880$ & No \\
\texttt{B C D H A} & $87{,}083{,}612$ & No \\
\texttt{C D H B A} & $89{,}074{,}820$ & Yes: $(1,0,2,1,2)$ \\
\texttt{B D C H A} & $13{,}703{,}683$ & No \\
\texttt{B D H C A} & $83{,}394{,}705$ & Yes: $(1,0,2,1,2)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Open questions and outlook}\label{sec:outlook}

Our results narrow the universal randomized metric distortion gap to less than $0.01$---specifically $[0.009794627149346,\, 0.009794627149348)$ between $1+2K_*$ and $2.12243$---and establish that optimal randomized voting strictly outperforms every fixed continuous nondecreasing $g$-stable lottery. Two natural directions remain open for closing the remaining gap:
\begin{enumerate}
  \item \emph{Upper bounds below $2.12094$.} Theorem~\ref{thm:barriers}(a) proves that improving the analysis of Exact Minimax below $2.12094$ requires going beyond balance-oblivious pointwise pair inequalities~\eqref{eq:pair-22}, for instance by coupling the complement $O = C\setminus(X\cup Y)$ into the equilibrium balance condition or introducing multi-set balance-dependent charging.
  \item \emph{Lower bounds beyond four exchangeable groups.} Theorem~\ref{thm:multilevel} rules out multi-level improvements above $1+2K_*$ across three broad four-group regimes, while Proposition~\ref{prop:five-group} demonstrates real double-inversion cost savings on five groups that nevertheless fall slightly short of $1+2K_*$ after taking the minimum over all outputs under fixed weights. Determining whether unrestricted five-group elections (with optimized dual weights and simultaneous multi-level roots) or small-group arbitrary interleavings with four or more levels can strictly exceed $1+2K_*$ remains an intriguing open problem.
\end{enumerate}

\appendix
\section{Complete rational certificates and verification instructions}\label{app:tables}

Tables~\ref{tab:cert-scores} and~\ref{tab:cert-prices} reproduce verbatim the complete $50$-knot score table $(x, f(x), g(x))$ and $132$-knot small-mass price table $(p, a(p), b(p))$ stored in \texttt{data/distortion\_cert.txt}. All values are exact terminating decimal rationals; $f,g$ are interpolated linearly on $[0,1]$ and $a,b$ are interpolated linearly on $[0, 0.64]$.

\paragraph{Reproducibility and Lean~4 formalization.}
Both companion Python verification scripts use only the Python~3.9+ standard library and exact integer/\texttt{Fraction} arithmetic (zero floating-point operations; run without \texttt{-O} so assertions remain enabled):
\begin{verbatim}
  python3 -B verify_distortion_ub.py
  python3 -B verify_multilevel_barrier.py
\end{verbatim}
From the directory containing \texttt{data/distortion\_cert.txt} and \texttt{data/cones.txt}, the first script certifies Theorems~\ref{thm:main-ub}--\ref{thm:barriers} in roughly $13$\,s ($237{,}239$ bivariate Bernstein cells, $712$ bands, $253{,}828$ band pairs, $1{,}209{,}082$ overlap brackets, the $2.1235$ separation, and both barriers), and the second script certifies Theorem~\ref{thm:multilevel} and Proposition~\ref{prop:five-group} in roughly $10$\,s ($1{,}009$ tight / $655$ coarse quartic tetrahedra, $5$ face triangles, $4{,}507$ cone systems totaling $186{,}360$ leaves, and the $120$-order five-group diagnostic). Both exit with code~$0$, empty standard error, and terminal line \texttt{PASS}.

Independently, the companion \texttt{lean4/} package (\texttt{Lean~4.36.0} + Mathlib, $115$ Lean files, $44{,}977$ lines) provides a complete end-to-end pure-kernel formalization of Theorems~\ref{thm:main-ub}, \ref{thm:separation}, and~\ref{thm:barriers} (along with Lemma~\ref{lem:biased-metric}, Theorem~\ref{thm:poly-lp}, and a self-contained iterated barycentric Sperner proof of Brouwer's fixed-point theorem). The exact $50$-knot score curve and $132$-knot price table are verified directly inside Lean's kernel via $O(h^2)$ secant--tangent boxes and a $179$-band, $2{,}041$-rectangle, $5{,}362$-bracket overlap tree (\texttt{decide +kernel}, zero \texttt{native\_decide}). Running
\begin{verbatim}
  cd lean4 && bash verify_lean.sh
\end{verbatim}
confirms zero forbidden constructs (\texttt{sorry}, \texttt{admit}, \texttt{axiom}, \nolinkurl{native_decide}, \texttt{unsafe}, \nolinkurl{implemented_by}, \texttt{partial}, \nolinkurl{set_option}), compiles all modules with zero warnings, and verifies via \nolinkurl{MetricDistortion/Verify.lean} that all seven exported unconditional theorems depend solely on \texttt{[propext, Classical.choice, Quot.sound]}:
\begin{itemize}\setlength{\itemsep}{1pt}
  \item \nolinkurl{randomized_metric_distortion_ub}, \nolinkurl{randomized_metric_distortion_strict_ub}, \nolinkurl{randomized_metric_distortion_flow_lp}, and \nolinkurl{theorem_1_exact_minimax_212243} (Theorem~\ref{thm:main-ub});
  \item \nolinkurl{theorem_2_fixed_activation_separation_21235} (Theorem~\ref{thm:separation});
  \item \nolinkurl{theorem_3a_payment_test_barrier_212094} and \nolinkurl{theorem_3b_fixed_table_barrier_212233} (Theorem~\ref{thm:barriers}).
\end{itemize}

\begin{table}[p]
\centering
\caption{Exact $50$-knot score certificate $(x, f(x), g(x))$ (from \texttt{distortion\_cert.txt}, block~1).}
\label{tab:cert-scores}
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
$x$ & $f(x)$ & $g(x)$ & $x$ & $f(x)$ & $g(x)$ \\
\midrule
0 & 0.4523823471 & 0.4639433761 & 0.775 & -0.213785 & -0.213785 \\
0.15 & 0.3314708463 & 0.3399418753 & 0.78 & -0.2209337514 & -0.2209337514 \\
0.18 & 0.3112150679 & 0.3151415824 & 0.785 & -0.2282766711 & -0.2282766711 \\
0.21 & 0.2903412887 & 0.2903412887 & 0.79 & -0.2358124999 & -0.2358124999 \\
0.23 & 0.2790042662 & 0.2790042662 & 0.795 & -0.2435038839 & -0.2435038839 \\
0.245 & 0.275474803 & 0.275474803 & 0.8 & -0.2513319916 & -0.2513319916 \\
0.255 & 0.270732517 & 0.270732517 & 0.805 & -0.2593360407 & -0.2593360407 \\
0.265 & 0.263507929 & 0.263507929 & 0.81 & -0.2675471468 & -0.2675471468 \\
0.275 & 0.2584207353 & 0.2584207353 & 0.815 & -0.2759912161 & -0.2759912161 \\
0.28 & 0.2582893622 & 0.2582893622 & 0.82 & -0.2845702176 & -0.2845702176 \\
0.285 & 0.2581659026 & 0.2581659026 & 0.825 & -0.2932406648 & -0.2932406648 \\
0.29 & 0.2581658926 & 0.2581658926 & 0.83 & -0.3020140107 & -0.3020140107 \\
0.295 & 0.2581658826 & 0.2581658826 & 0.835 & -0.3108407016 & -0.3108407016 \\
0.3 & 0.2546099655 & 0.2546099655 & 0.84 & -0.3197214917 & -0.3197214917 \\
0.305 & 0.2509978218 & 0.2509978218 & 0.845 & -0.3286571458 & -0.3286571458 \\
0.31 & 0.2473565099 & 0.2473565099 & 0.85 & -0.3376484395 & -0.3376484395 \\
0.315 & 0.2436862984 & 0.2436862984 & 0.855 & -0.3466961595 & -0.3466961595 \\
0.32 & 0.2399289568 & 0.2399289568 & 0.86 & -0.3582864061 & -0.3582864061 \\
0.325 & 0.2359706316 & 0.2359706316 & 0.865 & -0.3723693685 & -0.3723693685 \\
0.33 & 0.231215 & 0.231215 & 0.87 & -0.3864524309 & -0.3864524309 \\
0.335 & 0.226215 & 0.226215 & 0.875 & -0.4005355932 & -0.4005355932 \\
0.34 & 0.221215 & 0.221215 & 0.88 & -0.4146188556 & -0.4146188556 \\
0.345 & 0.216215 & 0.216215 & 0.9 & -0.4709520051 & -0.4709520051 \\
0.35 & 0.211215 & 0.211215 & 0.94 & -0.675 & -0.675 \\
0.561215 & 0 & 0 & 1 & -1 & -1 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Exact $132$-knot price certificate $(p, a(p), b(p))$ (from \texttt{distortion\_cert.txt}, block~2).}
\label{tab:cert-prices}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrr@{\quad}rrr@{\quad}rrr@{}}
\toprule
$p$ & $a(p)$ & $b(p)$ & $p$ & $a(p)$ & $b(p)$ & $p$ & $a(p)$ & $b(p)$ \\
\midrule
0 & 0.15 & 0.15 & 0.286 & 0.2632774515 & 0.3597906768 & 0.33 & 0.2694396184 & 0.3564607366 \\
0.05 & 0.15 & 0.2 & 0.287 & 0.2634509611 & 0.3597428594 & 0.331 & 0.2696138213 & 0.3565390895 \\
0.08 & 0.1536574846 & 0.2309073682 & 0.288 & 0.2636228845 & 0.3596916612 & 0.332 & 0.2697851545 & 0.3566120801 \\
0.1 & 0.1764455276 & 0.2640860658 & 0.289 & 0.2637932273 & 0.3596458229 & 0.333 & 0.2699536196 & 0.3566797108 \\
0.125 & 0.1990104153 & 0.2962376954 & 0.29 & 0.2639619951 & 0.3596005266 & 0.334 & 0.2701192176 & 0.356741984 \\
0.15 & 0.2165363299 & 0.3200835806 & 0.291 & 0.2641291934 & 0.3595498726 & 0.335 & 0.2702819499 & 0.3567989022 \\
0.175 & 0.230191633 & 0.3372662111 & 0.292 & 0.2642948278 & 0.3594959132 & 0.336 & 0.2704418178 & 0.3568504676 \\
0.2 & 0.2406893351 & 0.3489016356 & 0.293 & 0.2644589036 & 0.3594386601 & 0.337 & 0.2705988225 & 0.3568966826 \\
0.22 & 0.2471149518 & 0.3547197124 & 0.294 & 0.2646214265 & 0.3593781246 & 0.338 & 0.2707529653 & 0.3569375497 \\
0.235 & 0.2516162051 & 0.3576878669 & 0.295 & 0.2647824018 & 0.3593143184 & 0.339 & 0.2709042474 & 0.3569730711 \\
0.24 & 0.2530322316 & 0.3584281727 & 0.296 & 0.2649414201 & 0.3592463762 & 0.34 & 0.2710526703 & 0.3570032494 \\
0.245 & 0.2543923887 & 0.35904522 & 0.297 & 0.2650980739 & 0.3591851531 & 0.341 & 0.271198235 & 0.3570280868 \\
0.25 & 0.2556940278 & 0.3595331653 & 0.298 & 0.2652523716 & 0.3591199472 & 0.342 & 0.2713409429 & 0.3570475858 \\
0.255 & 0.2569345653 & 0.359875747 & 0.299 & 0.2654043212 & 0.3590498345 & 0.343 & 0.2714807953 & 0.3570617486 \\
0.256 & 0.2571752874 & 0.3599279249 & 0.3 & 0.2655539311 & 0.3589748321 & 0.344 & 0.2716177934 & 0.3570705777 \\
0.257 & 0.257413316 & 0.3599827085 & 0.301 & 0.2657012027 & 0.3588949433 & 0.345 & 0.2717519385 & 0.3570740755 \\
0.258 & 0.2576486609 & 0.3600353737 & 0.302 & 0.2658461378 & 0.3588101716 & 0.346 & 0.2718832319 & 0.3570722443 \\
0.259 & 0.2578813319 & 0.3600821844 & 0.303 & 0.2659887444 & 0.3587205338 & 0.347 & 0.2720116748 & 0.3570650865 \\
0.26 & 0.2581113388 & 0.360123162 & 0.304 & 0.2661290306 & 0.3586260468 & 0.348 & 0.2721372685 & 0.3570526044 \\
0.261 & 0.2583386913 & 0.3601583278 & 0.305 & 0.2662670044 & 0.3585267275 & 0.349 & 0.2722600142 & 0.3570348004 \\
0.262 & 0.2585633991 & 0.3601877029 & 0.306 & 0.2664026705 & 0.3584318776 & 0.35 & 0.2723799133 & 0.3570116768 \\
0.263 & 0.2587854719 & 0.3602113084 & 0.307 & 0.2665360335 & 0.3583357572 & 0.355 & 0.2729367527 & 0.3568163488 \\
0.264 & 0.2590049191 & 0.3602291653 & 0.308 & 0.2666671013 & 0.3582348949 & 0.36 & 0.2734226143 & 0.3564883861 \\
0.265 & 0.2592217504 & 0.3602412945 & 0.309 & 0.2667958819 & 0.3581293071 & 0.37 & 0.2741820325 & 0.3554357302 \\
0.266 & 0.2594361043 & 0.3602479996 & 0.31 & 0.2669223832 & 0.3580190101 & 0.38 & 0.2746594198 & 0.3538560486 \\
0.267 & 0.259648119 & 0.3602590217 & 0.311 & 0.2670466095 & 0.3579040132 & 0.4 & 0.2747730721 & 0.3491248965 \\
0.268 & 0.2598578029 & 0.3602680805 & 0.312 & 0.2671685656 & 0.3577843258 & 0.42 & 0.2737863713 & 0.3423137683 \\
0.269 & 0.2600651644 & 0.3602721077 & 0.313 & 0.267288259 & 0.3576599639 & 0.44 & 0.2717045685 & 0.3334378645 \\
0.27 & 0.2602702118 & 0.3602711215 & 0.314 & 0.2674056977 & 0.3575309436 & 0.46 & 0.2685755003 & 0.3229117722 \\
0.271 & 0.2604729536 & 0.3602629796 & 0.315 & 0.2675208893 & 0.3573972809 & 0.48 & 0.264387745 & 0.3104749314 \\
0.272 & 0.260673398 & 0.3602498467 & 0.316 & 0.2676347904 & 0.3572683769 & 0.5 & 0.2593640268 & 0.2976319425 \\
0.273 & 0.2608715534 & 0.3602317407 & 0.317 & 0.2677459639 & 0.3571394103 & 0.52 & 0.253785775 & 0.2858370262 \\
0.274 & 0.2610674278 & 0.3602086796 & 0.318 & 0.2678544141 & 0.3570048825 & 0.54 & 0.2473573704 & 0.2726756855 \\
0.275 & 0.2612610295 & 0.3601806811 & 0.319 & 0.2679601453 & 0.3568648025 & 0.55 & 0.2438363234 & 0.2656258718 \\
0.276 & 0.2614526548 & 0.3601525887 & 0.32 & 0.2680631619 & 0.356719179 & 0.56 & 0.240169743 & 0.2585879001 \\
0.277 & 0.2616425985 & 0.3601294215 & 0.321 & 0.2681809258 & 0.3566142652 & 0.57 & 0.2362359704 & 0.2513842944 \\
0.278 & 0.2618308667 & 0.3601026533 & 0.322 & 0.2682959359 & 0.3565037798 & 0.58 & 0.2322185041 & 0.2443011296 \\
0.279 & 0.2620174652 & 0.3600722969 & 0.323 & 0.2684082219 & 0.3563973515 & 0.59 & 0.2281488695 & 0.237367815 \\
0.28 & 0.2622024001 & 0.3600383652 & 0.324 & 0.2685177887 & 0.3562882338 & 0.6 & 0.2240134832 & 0.2305484167 \\
0.281 & 0.2623856783 & 0.3599986937 & 0.325 & 0.2686246354 & 0.3561736766 & 0.61 & 0.2197949851 & 0.2237321919 \\
0.282 & 0.2625673065 & 0.3599554667 & 0.326 & 0.268793274 & 0.3562416318 & 0.62 & 0.2154934297 & 0.2169086894 \\
0.283 & 0.2627472907 & 0.3599135992 & 0.327 & 0.2689590895 & 0.3563043114 & 0.63 & 0.2113110079 & 0.2113110079 \\
0.284 & 0.2629256366 & 0.3598760899 & 0.328 & 0.269122084 & 0.3563617194 & 0.635 & 0.209320099 & 0.209320099 \\
0.285 & 0.2631023501 & 0.3598351013 & 0.329 & 0.2692822596 & 0.3564138598 & 0.64 & 0.2073041398 & 0.2073041398 \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\bibliographystyle{plainnat}
\bibliography{refs}

\begin{thebibliography}{27}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Anshelevich and Postl(2017)]{AP17}
Elliot Anshelevich and John Postl.
\newblock Randomized social choice functions under metric preferences.
\newblock \emph{Journal of Artificial Intelligence Research}, 58:\penalty0
  797--827, 2017.
\newblock \doi{10.1613/jair.5340}.

\bibitem[Anshelevich et~al.(2015)Anshelevich, Bhardwaj, and Postl]{ABP15}
Elliot Anshelevich, Onkar Bhardwaj, and John Postl.
\newblock Approximating optimal social choice under metric preferences.
\newblock In \emph{Proceedings of the 29th AAAI Conference on Artificial
  Intelligence (AAAI)}, pages 777--783, 2015.
\newblock \doi{10.1609/aaai.v29i1.9308}.

\bibitem[Anshelevich et~al.(2018)Anshelevich, Bhardwaj, Elkind, Postl, and
  Skowron]{ABEPS18}
Elliot Anshelevich, Onkar Bhardwaj, Edith Elkind, John Postl, and Piotr
  Skowron.
\newblock Approximating optimal social choice under metric preferences.
\newblock \emph{Artificial Intelligence}, 264:\penalty0 27--51, 2018.
\newblock \doi{10.1016/j.artint.2018.07.006}.

\bibitem[Bae(2026)]{Bae26}
Ji~Ho Bae.
\newblock A counterexample to the coalition {LP} conjecture for metric
  distortion.
\newblock Zenodo preprint, \texttt{doi:10.5281/zenodo.23287878}, October 2026.

\bibitem[Cai et~al.(2026)Cai, Frank, Hastings, Ramakrishnan, Wang, and
  Ye]{CFHRWY26}
Ziyi Cai, Fabian Frank, Jabari Hastings, Prasanna Ramakrishnan, Kangning Wang,
  and Qilin Ye.
\newblock Stable voting rules on the edge of optimal metric distortion.
\newblock arXiv preprint \texttt{arXiv:2609.08259v2}, November 2026.

\bibitem[Charikar and Ramakrishnan(2022)]{CR22}
Moses Charikar and Prasanna Ramakrishnan.
\newblock Metric distortion bounds for randomized social choice.
\newblock In \emph{Proceedings of the 33rd Annual ACM-SIAM Symposium on
  Discrete Algorithms (SODA)}, pages 2986--3004, 2022.
\newblock \doi{10.1137/1.9781611977073.116}.

\bibitem[Charikar et~al.(2024)Charikar, Ramakrishnan, Wang, and Wu]{CRWW24}
Moses Charikar, Prasanna Ramakrishnan, Kangning Wang, and Hongxun Wu.
\newblock Breaking the metric voting distortion barrier.
\newblock \emph{Journal of the ACM}, 71\penalty0 (6):\penalty0 42:1--42:33,
  2024.
\newblock \doi{10.1145/3689625}.

\bibitem[Charikar et~al.(2025{\natexlab{a}})Charikar, Lassota, Ramakrishnan,
  Vetta, and Wang]{CLRVW25}
Moses Charikar, Alexandra Lassota, Prasanna Ramakrishnan, Adrian Vetta, and
  Kangning Wang.
\newblock Six candidates suffice to win a voter majority.
\newblock In \emph{Proceedings of the 57th Annual ACM Symposium on Theory of
  Computing (STOC)}, pages 1590--1601, 2025{\natexlab{a}}.
\newblock \doi{10.1145/3717823.3718235}.

\bibitem[Charikar et~al.(2025{\natexlab{b}})Charikar, Ramakrishnan, Tan, and
  Wang]{CRTW25}
Moses Charikar, Prasanna Ramakrishnan, Zihan Tan, and Kangning Wang.
\newblock Metric distortion for tournament voting and beyond.
\newblock In \emph{Proceedings of the 26th ACM Conference on Economics and
  Computation (EC)}, pages 790--818, 2025{\natexlab{b}}.
\newblock \doi{10.1145/3736252.3742629}.

\bibitem[Cheng et~al.(2020)Cheng, Jiang, Munagala, and Wang]{CJMW20}
Yu~Cheng, Zhihao Jiang, Kamesh Munagala, and Kangning Wang.
\newblock Group fairness in committee selection.
\newblock \emph{ACM Transactions on Economics and Computation}, 8\penalty0
  (4):\penalty0 23:1--23:18, 2020.
\newblock \doi{10.1145/3417750}.

\bibitem[Feldman et~al.(2016)Feldman, Fiat, and Golomb]{FFG16}
Michal Feldman, Amos Fiat, and Iddan Golomb.
\newblock On voting and facility location.
\newblock In \emph{Proceedings of the 17th ACM Conference on Economics and
  Computation (EC)}, pages 269--286, 2016.
\newblock \doi{10.1145/2940716.2940725}.

\bibitem[Fishburn(1984)]{Fis84}
Peter~C. Fishburn.
\newblock Probabilistic social choice based on simple voting comparisons.
\newblock \emph{The Review of Economic Studies}, 51\penalty0 (4):\penalty0
  683--692, 1984.
\newblock \doi{10.2307/2297786}.

\bibitem[Frank(2026)]{Fra26}
Fabian Frank.
\newblock An improved bound for the randomized metric distortion problem.
\newblock arXiv preprint \texttt{arXiv:2608.17863}, 2026.

\bibitem[Gkatzelis et~al.(2020)Gkatzelis, Halpern, and Shah]{GHS20}
Vasilis Gkatzelis, Daniel Halpern, and Nisarg Shah.
\newblock Resolving the optimal metric distortion conjecture.
\newblock In \emph{Proceedings of the 61st Annual IEEE Symposium on Foundations
  of Computer Science (FOCS)}, pages 1427--1438, 2020.
\newblock \doi{10.1109/FOCS46700.2020.00134}.

\bibitem[Goel et~al.(2017)Goel, Krishnaswamy, and Munagala]{GKM17}
Ashish Goel, Anilesh~K. Krishnaswamy, and Kamesh Munagala.
\newblock Metric distortion of social choice rules: Lower bounds and fairness
  properties.
\newblock In \emph{Proceedings of the 18th ACM Conference on Economics and
  Computation (EC)}, pages 287--304, 2017.
\newblock \doi{10.1145/3033274.3085138}.

\bibitem[Gross et~al.(2017)Gross, Anshelevich, and Xia]{GAX17}
Stephen Gross, Elliot Anshelevich, and Lirong Xia.
\newblock Vote until two of you agree: Mechanisms with small distortion and
  sample complexity.
\newblock In \emph{Proceedings of the 31st AAAI Conference on Artificial
  Intelligence (AAAI)}, pages 544--550, 2017.
\newblock \doi{10.1609/aaai.v31i1.10587}.

\bibitem[Kempe(2020)]{Kem20}
David Kempe.
\newblock An analysis framework for metric voting based on {LP} duality.
\newblock In \emph{Proceedings of the 34th AAAI Conference on Artificial
  Intelligence (AAAI)}, pages 2079--2086, 2020.
\newblock \doi{10.1609/aaai.v34i02.5581}.

\bibitem[Kizilkaya and Kempe(2022)]{KK22}
Fatih~Erdem Kizilkaya and David Kempe.
\newblock Plurality veto: A simple voting rule achieving optimal metric
  distortion.
\newblock In \emph{Proceedings of the 31st International Joint Conference on
  Artificial Intelligence (IJCAI)}, pages 349--355, 2022.
\newblock \doi{10.24963/ijcai.2022/50}.

\bibitem[Kizilkaya and Kempe(2023)]{KK23}
Fatih~Erdem Kizilkaya and David Kempe.
\newblock Generalized veto core and a practical voting rule with optimal metric
  distortion.
\newblock In \emph{Proceedings of the 24th ACM Conference on Economics and
  Computation (EC)}, pages 913--936, 2023.
\newblock \doi{10.1145/3580507.3597798}.

\bibitem[Kreweras(1965)]{Kre65}
Germain Kreweras.
\newblock Aggregation of preference orderings.
\newblock In \emph{Mathematics and Social Sciences I: Proceedings of the
  Seminars of Menthon-Saint-Bernard, France (1--27 July 1960) and of
  G{\"o}sing, Austria (3--27 July 1962)}, pages 73--79, 1965.

\bibitem[Munagala and Wang(2019)]{MW19}
Kamesh Munagala and Kangning Wang.
\newblock Improved metric distortion for deterministic social choice rules.
\newblock In \emph{Proceedings of the 20th ACM Conference on Economics and
  Computation (EC)}, pages 245--262, 2019.
\newblock \doi{10.1145/3328526.3329550}.

\bibitem[Procaccia and Rosenschein(2006)]{PR06}
Ariel~D. Procaccia and Jeffrey~S. Rosenschein.
\newblock The distortion of cardinal preferences in voting.
\newblock In \emph{Proceedings of the 10th International Workshop on
  Cooperative Information Agents (CIA)}, pages 317--331, 2006.
\newblock \doi{10.1007/11839354_23}.

\bibitem[Pulyassary and Swamy(2021)]{PS21}
Haripriya Pulyassary and Chaitanya Swamy.
\newblock On the randomized metric distortion conjecture.
\newblock arXiv preprint \texttt{arXiv:2111.08698}, 2021.

\bibitem[Shah(2026)]{Sha26}
Nisarg Shah.
\newblock Draw, then draw: The metric distortion of random-size stable
  lotteries.
\newblock arXiv preprint \texttt{arXiv:2608.29308v3}, December 2026.

\bibitem[{Truth Mines}(2026{\natexlab{a}})]{TM26two}
{Truth Mines}.
\newblock The sharp two-level case of randomized metric distortion (and sharp
  four-candidate, five-candidate, three-ranking, and prefix--pairwise
  theorems).
\newblock Lean~4 formalizations, GitHub repository
  \url{https://github.com/tomato414941/truth-mines}
  (\texttt{TruthMines/Results/MetricVoting/}, commits \texttt{40df415},
  \texttt{f4c8ce7}, \texttt{535a8c5}, \texttt{cef46b0}, \texttt{6815bbb},
  Dec.~20--21, 2026), December 2026{\natexlab{a}}.

\bibitem[{Truth Mines}(2026{\natexlab{b}})]{TM26ub}
{Truth Mines}.
\newblock Randomized metric distortion below the optimal stability guarantee.
\newblock Lean~4 formalization and integer certificate, GitHub repository
  \url{https://github.com/tomato414941/truth-mines} (commit \texttt{27531d5},
  Dec.~21, 2026), December 2026{\natexlab{b}}.

\bibitem[Ye(2026)]{Ye26}
Qilin Ye.
\newblock Half veto, half maximal lottery, five-halves distortion.
\newblock arXiv preprint \texttt{arXiv:2608.21202}, 2026.

\end{thebibliography}

\end{document}